\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exceptional Sets and Additive Energy for Simultaneous Prime Triples Along Pythagorean Square Shifts},pdfauthor={Yuhao Yao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\p}{\mathbb P}
\newcommand{\ind}{\mathrm{1}}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}

\newcommand{\W}{\mathcal W}
\newcommand{\D}{\mathcal D}

\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\begin{document}
\title[Exceptional sets for simultaneous prime triples]{Exceptional Sets and Additive Energy for Simultaneous Prime Triples Along Pythagorean Square Shifts}
\author{Yuhao Yao}
\email{yaoyuhao03@zju.edu.cn}
\date{December 15, 2026. Author review draft}
\begin{abstract}
For a large even integer $N$ and $N/3\le a\le 2N/3$, we ask
how often the prime pair
$a-32k^2,N-a-18k^2$ can be completed by a prime at $a$ and,
possibly with a different witness, by a prime at $N-a$.
The same $k$ must work in both counts. We give a proposed proof
that, outside $O_\eps(X^{25/128+\eps})$ exceptions up to $X$,
a positive proportion of the multiples of $30$ up to $(\log N)^{5/2}$
give $\gg N/(\log N)^3$ witnesses in each count.
For every probability weight on the exceptions in $[X,11X/10]$,
the proposed lower bound on its additive energy of any fixed order
is $X^{-25/128-\eps}$. It combines simultaneous recurrence of two prime correlations,
a character estimate on square differences, and a real minorant whose
composite terms involve at most five prime factors.
\end{abstract}
\maketitle
\section{The two counts}
Write $\p$ for the primes. For $N\ge4$ put
\[
 \mathcal K(N)=\{1\le k\le(\log N)^{5/2}:30\mid k\}.
\]
Let $L_k(N)$ and $R_k(N)$ count integers $a$ in $[N/3,2N/3]$ for which
\[
 a-32k^2,\quad N-a-18k^2
\]
are primes and for which, respectively, $a$ or $N-a$ is prime. The
relation $18+32=50$ comes from $3^2+4^2=5^2$ after multiplication
by two. The problem of obtaining common shifts occurs in the
Goldbach project \cite{project}. It asks for a bound for every
sufficiently large even $N$. Here the object of study is its exceptional set.

For $c>0$ let $\B_c(X)$ be the even $N\in[X,11X/10]$ with
\begin{equation}\label{bad}
 \#\{k\in\mathcal K(N):\min(L_k(N),R_k(N))\ge cN/(\log N)^3\}
       < c|\mathcal K(N)|.
\end{equation}
Put $e(t)=\exp(2\pi it)$, $\T=\R/\Z$ with probability Haar measure,
$\wh f(\alpha)=\sum_n f(n)e(n\alpha)$ and $\|t\|=\mathrm{dist}(t,\Z)$.
We use $*$ for additive convolution and $\star$ for Dirichlet convolution.
For a finitely supported probability $\mu$ on $\Z$ set
\[
 E_s(\mu)=\|\mu^{*s}\|_2^2=\int_{\T}|\wh\mu|^{2s}.
\]
This is the probability that two independent sums of $s$ samples
from $\mu$ are equal.
\begin{theorem}\label{main}
There is an absolute $c>0$ such that, for each fixed integer $s\ge1$
and each $\eps>0$, every probability $\mu$ supported on $\B_c(X)$ satisfies
\[
                     E_s(\mu)\ge X^{-25/128-\eps}
\]
for all sufficiently large $X$ depending on $s,\eps$.
\end{theorem}
\begin{cor}\label{cor}
The number of even $4\le N\le X$ satisfying \eqref{bad} is
$O_\eps(X^{25/128+\eps})$. If $A\subseteq\B_c(X)$, then the number of
solutions of $a_1+\cdots+a_s=b_1+\cdots+b_s$ in $A^{2s}$ is at least
$|A|^{2s}X^{-25/128-\eps}$ for fixed $s,\eps$ and large $X$.
\end{cor}
\begin{proof}
Apply the theorem to the uniform measure on a nonempty set $A$.
For $s=1$ take the whole exceptional set and sum over intervals
of ratio $11/10$. The empty case is immediate.
\end{proof}

In particular, let $r_{s,A}(n)$ count ordered representations of
$n$ as a sum of $s$ members of $A$. If $r_{s,A}(n)\le R_0$ for all
$n$, then $|A|\le R_0^{1/s}X^{(\theta+\eps)/s}$, where
$\theta=25/128$. Indeed $\sum_n r_{s,A}(n)^2\le R_0|A|^s$.
This illustrates why a statement for all measures contains more
information than a count of exceptions.

\subsection{Outline and provenance}
The two witnesses in \eqref{bad} need not coincide. Even positive
means for both counts could arise on disjoint sets of shifts.
We first prove a lower bound for a product of two correlations,
using the mass near zero of two positive spectral measures.
An eighteenth trace then permits a reflected sieve weight,
including its twists by primitive characters.

Our use of a character correction to a Ramanujan model is related
to Green's treatment of shifted primes \cite{green}. Droll's work
on binary Goldbach \cite[Sections 4 and 6]{droll}, especially the weighted Schur
argument and the expansion by a stopping divisor, motivates the
passage from an exceptional measure to a frequency band. The
additional factor in the present convolution is a pair of primes
at a specified square difference. We choose the model before
choosing a shift that detects failure. A second difficulty is
that a short factor in a bilinear sum may give too wide a band.
We either combine many such bands by a lattice count or smooth
the exceptional measure and repeat the argument.

Sections \ref{sec:setup}--\ref{sec:trace} treat prime pairs.
Sections \ref{sec:minor}--\ref{sec:positive} construct and test the
reflected model. Sections \ref{sec:bad}--\ref{sec:match} compare
its transform to the arithmetic minorant. The last two sections
extract a frequency band and conclude the proof. A point mass has
energy one at every order, so the theorem allows isolated exceptions.

\section{Weights on a long interval}\label{sec:setup}
Write $L=\log X$, $l=\log L$, $t_0=\log l$, and take $X$ sufficiently
large throughout. The letter $C$ may denote different absolute
constants. Write $\tau(n)$ for the divisor function and $\omega(n)$
for the number of distinct prime factors. We use the standard
bound $\tau(n)=\exp(O(L/l))$ for $1\le n\le X^{O(1)}$ and its
fixed-order analogues. Fix $w\ge 100$, to be increased later, and put
\[
 W=\prod_{p\le w}p,\quad \rho_W=\varphi(W)/W,\quad
 I=[.4X,.6X],\quad J=\lfloor L^{5/2}/(30W)\rfloor,\quad
 f(n)=\ind_{\p}(n)\log n
\]
for $n>0$, with $f=0$ elsewhere. Fix an even class for $N$ modulo $W$.
Choose $b$ with $b,N-b$ both units modulo $W$, by the Chinese remainder
theorem. For either ordering $(A,B)$ of $(28800,16200)$ put
\begin{align*}
 h&=AW^2j^2,\qquad h'=BW^2j^2,\qquad y=N-h',\qquad 1\le j\le J,\\
 F_j(n)&=\ind_{n,n-h\in I}\ind_{n\equiv b\bmod W} f(n)f(n-h).
\end{align*}
Dependence on the ordering is implicit. The reflected variable
$m=y-n$ lies in $[.39X,.71X]$. Fix $0\le w_0\le1$ smooth with
compact support in $(1/3,3/4)$ and equal to one on $[.39,.71]$.
The substitution $k=30Wj$ and $a=n$ in the first ordering, $a=N-n$
in the second, gives injective maps from the witnesses in
$(F_j*f)(y)$ to the corresponding original counts. In both cases
$a$ is in the required interval. Each witness has weight at most $L^3$.

Take real smooth functions $\psi,\omega_0$ supported on $[-1,1]$,
with $\psi(0)>0$, $\int_0^\infty\psi'(u)^2\dd u=1$,
$0\le\omega_0\le1$ and $\omega_0=1$ on $[0,.9]$. Write $\mu_M$
for the M\"obius function. Put $R_v=X^{1/512}$, $R=X^{.001}$ and
\begin{align}
 V(n)&=\log R_v\left(\sum_{d\mid n}\mu_M(d)\psi(\log d/\log R_v)\right)^2,\notag\\
 T(n)&=\sum_{q\le R}\frac{\mu_M(q)c_q(n)}{\varphi(q)}
                    \omega_0(\log q/\log R),\quad
 c_q(n)=\sum_{a\bmod q}^{*}e(an/q).\label{weights}
\end{align}
A star on a residue sum means units. The weight $V$ majorizes $f$
up to an absolute constant on $I$, and $T$ may have either sign.
The identity $c_q(n)=\sum_{d\mid(q,n)}d\mu_M(q/d)$ gives
$|T(n)|\le X^{o(1)}$ for $1\le n\ll X$.

\subsection{Correlations with repetitions}
We record the local calculation used in two different matrices.
Consider $v\le18$ copies of $\rho_W V$ and $a\le18$ copies of
$\rho_W T$ at forms $\pm Wz+c_i$ of size $\asymp X$ on an interval
of length $\asymp_W X$, with $(c_i,W)=1$. Identify equal rational
roots, with $d$ distinct roots in all. Each $T$ may be multiplied
by $\chi$ or $\bar\chi$ of its argument for one primitive character
of conductor $r\le X^{.805}$, or take all twists trivial. Write
$\Xi_p$ for the product of the local twists, $1$ if $p\nmid r$.
Average over a complete residue system modulo $p^{\max(1,v_p(r))}$
using $\E_p$. With $\lambda_i$ the forms, put
\[
 \beta_p=(1-1/p)^{-d}\E_p\prod_i\ind_{p\nmid\lambda_i},\qquad
 \gamma_p=\begin{cases}
  \E_p\Xi_p & p\mid W,\\
  (1-1/p)^{-d}\E_p\Xi_p\prod_i\ind_{p\nmid\lambda_i}&p>w .
 \end{cases}
\]
\begin{lem}\label{local}
The interval average of the product is $O_W(L^{v+a-d+o(1)})$.
If all roots are distinct it equals $\prod_p\gamma_p+O_W(L^{-1+o(1)})$.
The bounds are uniform in the forms and the character.
\end{lem}
\begin{proof}
Expand the divisibility conditions. The sum of absolute coefficients
of a $T$ is at most $\sum_{q\le R}\sigma_1(q)/\varphi(q)\ll R^{1+o(1)}$,
where $\sigma_1$ sums divisors. Counting each compatible system
also modulo $r$ gives a total boundary error
$\ll_W X^{-1+o(1)}r R_v^{2v}R^a=o(X^{-.09})$.
For the complete mean write each cutoff as
$\int \phi(u)e^{-(1+iu)x}\dd u$ with $\phi$ Schwartz.
Allocate two indices to each $V$ and one to each $T$, with
$z_i=(1+iu_i)/\log R_i$ for the corresponding length.
At a prime the factors inside $\E_p$, in addition to $\Xi_p$, are
$1-\ind_{p\mid\lambda_i}p^{-z_i}$ for a vertex index and
$1-c_p(\lambda_i)p^{-z_i}/(p-1)$ for a $T$ index.
Absolute expansion costs at most $1+O(p^{-1-1/\log R_v})$
at $p>w$, since a nonempty choice costs $O(1/p)$ on average
before the decay. The total cost is polynomial in $L$.

For each group $I'$ of indices at one root, write $z_S=\sum_{i\in S}z_i$.
Divide the local average by
\[
 Z_p=\prod_{I'}\prod_{\varnothing\ne S\subseteq I'}
       (1-p^{-1-z_S})^{(-1)^{|S|+1}}
            \prod_{i\text{ a }T\text{ index}}(1-p^{-1-z_i})^{-1}.
\]
Outside primes dividing $Wr$ or a nonzero root difference after
clearing denominators, the terms of degree one in $1/p$ agree.
Indeed, the coefficient is the sum over groups of
$\prod_{i\in I'}(1-p^{-z_i})-1$, plus $\sum_{i\text{ a }T\text{ index}}p^{-z_i}$.
Thus the quotient is $1+O(p^{-2})$ with first derivatives
$O(p^{-2}\log p)$. At exceptional primes $p>w$ its modulus is
$\le1+C/p$ and derivatives are $O((\log p)/p)$, by separating the
root classes. Their product of distinct primes divides an integer
of size $X^{O(1)}$. Splitting at $L$ gives
$\sum 1/p\le\log\log L+O(1)$ and $\sum(\log p)/p\ll\log L$ there.
Telescoping to $\mathbf z=0$ costs
$O_W((1+\max|u_i|)L^{-1+o(1)})$ without dividing by a local mean.

Restrict to $\max|u_i|\le\sqrt L$ by rapid decay.
The Laurent expansion of $\zeta(1+z_S)$ replaces each Euler product
of $1-p^{-1-z_S}$ by $z_S(1+O(|z_S|))$.
The net power of $L$, including vertex prefactors, is $v+a-d$.
The remaining kernels grow at most polynomially in the $u_i$.
For distinct roots a vertex kernel integrates to
$\int_0^\infty\psi'(x)^2\dd x$ by writing
$1/(z_1+z_2)$ as a Laplace integral. Each $T$ gives $\omega_0(0)$.
The normalized quotient at zero, including the factors $\rho_W$,
is exactly $\prod_p\gamma_p$. This proves both assertions.
\end{proof}

\subsection{A Fourier coefficient bound}
Writing $V=\sum_{q\le R_v^2}a(q)c_q$, expansion of the square gives
\[
 a(q)=\log R_v\sum_{q\mid[d_1,d_2]}
 \frac{\mu_M(d_1)\mu_M(d_2)\psi(\log_{R_v}d_1)\psi(\log_{R_v}d_2)}
 {[d_1,d_2]},
\]
where brackets mean least common multiple. For squarefree $q$,
$|a(q)|\ll C^{\omega(q)}/q$ and $a(q)\to\mu_M(q)/\varphi(q)$ for
fixed $q$. Other coefficients vanish. Indeed in the preceding
two-index calculation the local factor at $p\mid q$ becomes
$(-p^{-z_1}-p^{-z_2}+p^{-z_1-z_2})/p$, whereas the unmodified
factor is one plus this expression. Dividing by the same $Z_p$
gives $O(1/p)$ and at zero changes the normalized factor by
$-1/(p-1)$. The Schwartz tail still has the factor $C^{\omega(q)}/q$.
On writing $V_b(x)=\rho_W V(Wx+b)$ this yields
\begin{equation}\label{expV}
 V_b(x)=\sum_{(r,W)=1}a_W(r)c_r(Wx+b),\quad
 a_W(r)=\rho_W\sum_{d\mid W}\mu_M(d)a(rd).
\end{equation}
The same limit holds for fixed $r$ by
$\rho_W\sum_{d\mid W}1/\varphi(d)=1$. The bound now has a constant
depending on $W$. Also $\sum_r\varphi(r)|a_W(r)|^2\ll_W L$,
by Lemma \ref{local} with two copies, or its complete mean.

\section{Two prime correlations at the same shift}\label{sec:sync}
Set $I_b=\{x:Wx+b\in I\}$, $H_b=|I_b|$,
$g(x)=\rho_W\ind_{I_b}(x)f(Wx+b)$ and
\[
 C_A(j)=H_b^{-1}\sum_x g(x)g(x-AWj^2),\qquad
 \dd\sigma(\alpha)=H_b^{-1}|\wh g(\alpha)|^2\dd\alpha.
\]
\begin{prop}\label{sync}
There is an absolute $\delta>0$ such that for all sufficiently large
fixed $w$ and then all sufficiently large $X$, at least $\delta J$
indices satisfy $C_{28800}(j),C_{16200}(j)\ge\delta$.
\end{prop}

\subsection{Sparse frequency cells}
Fix a positive $d$ whose prime factors divide $W$. Write
$M=\lfloor J/d\rfloor$, $H=M^2$, $K=AWd^2$, and let $\sigma_d$
be the image of $\sigma$ under $\alpha\mapsto K\alpha$.
Partition $\T$ into $H$ equal half-open cells.
For $\sum_{j\le M}|h_j|^2\le M$ let
$U(\alpha)=|M^{-1}\sum_{j\le M}h_je(j^2\alpha)|$.
\begin{lem}\label{cells}
For any union $S$ of $m\le L^{.58}$ cells,
$\sigma_d(S)\ll_{W,d} m^{.18}$. For fixed $m$ the limsup of the
supremum is $\ll m^{.18}$ with absolute constant. For $0<\eta<1$,
\[
 \limsup_X\sup_h\int_{U<\eta} U\dd\sigma_d\ll\eta^{5/41}.
\]
The last constant is absolute.
\end{lem}
\begin{proof}
For points $x_i$, $1\le i\le m$, of bounded occupancy in arcs of
length $1/H$, consider the nonnegative symmetric matrix
\[
 D_{ij}=\sum_{q\le m}q^{-1+.001}\sum_{a\bmod q}^*
 \frac{\ind_{\|x_i-x_j-a/q\|\le m^2/H}}{1+H\|x_i-x_j-a/q\|}.
\]
Its norm is $O(m^{.18})$, also for $m\le 5L^{.58}$.
In a closed walk of length six the six rationals sum to zero
modulo one, since $6m^8<H$. Given the fractions, summing over
vertices costs $O(m\log^5(2m))$ by shells of width $1/H$.
For denominators $q_i$ with least common multiple $D_0$,
even allowing all numerators gives only $\prod q_i/D_0$ choices,
by the image size of the addition map. The fraction weights thus
cost at most $m^{.006}\sum_{D_0\le m^6}\tau(D_0)^6/D_0\ll m^{.036}$,
using $\tau(n)^6\ll n^{.005}$. This bounds $\tr D^6$ as required.

For clarity, localize with
$G_x(u)=H^{-1}\sum_{j=1}^H g(x+Kj)e(ju)$.
Summing $|G_x(u)|^2$ over $x$ by Parseval convolves $H_b\sigma_d$
with $|H^{-1}\sum_{j\le H}e(ju)|^2$. The kernel has integral
$\gg 1/H$ within distance $1/H$ of zero. Enlarge $S$ by one cell
on either side, and integrate over a common offset in $[0,1/H)$.
Consequently $\sigma_d(S)$ is bounded by a constant times the
supremum over offsets of $H_b^{-1}\sum_x\sum_i|G_x(x_i)|^2$,
where the $x_i$ are the shifted left endpoints of the enlarged cells.
The $x$ interval can be taken of length $H_b+O(KH)$.
By $g\ll V_b$ the inner sum is bounded by a constant times
$M_x\|K_x\|_{\op}$, where
\[
 M_x=H^{-1}\sum_{j\le H} V_b(x+Kj),\quad
 K_x(i,i')=H^{-1}\sum_{j\le H} V_b(x+Kj)e(j(x_i-x_{i'})).
\]
Indeed use the Gram matrix of rows weighted by $\sqrt{V_b/H}$.
The limsup of $\E_x M_x^2$ is absolutely bounded. Equal positions
cost $O_W(L/H)$ by Lemma \ref{local}, and unequal positions cost
$\ll\prod_{p\mid j-j'}(1+2/p)+o_W(1)$, of bounded mean by
expansion over squarefree divisors.

Apply \eqref{expV}, now writing $m$ for the enlarged cell count.
For $r\le m$ the near terms are dominated entrywise by a constant
times $D$, since $WK$ permutes the units by multiplication.
The far terms have row sum $O_W(m^{.001})$ by the geometric sum.
For $r>m$, average the squared modulus of one entry over $x$.
Distinct reduced frequencies are separated by $\ge R_v^{-4}$
after multiplication by $W$. The off-diagonal cost is
$O_W(X^{-1}R_v^{8+o(1)})$ by the coefficient bound. For
$Z<r\le 2Z$, $Z\le H$, spacing gives squared normalized geometric
sums totaling $O(1+Z^2/H)$, uniformly in the offset.
For $r>H$ the analogous sum at one denominator is $O(r/H)$.
Since $r/\varphi(r)\ll\log(2r)$, the mean squared Hilbert--Schmidt
norm of this tail is
\[
 \ll_W m^2(m^{-2+.002}+H^{-1+.002}+L^2/H+X^{-.9}).
\]
Cauchy's inequality proves the first assertion. For fixed $m$,
first cut the tail at a fixed large denominator, use the absolute
limiting coefficients below it, then send the cutoff to infinity.
This removes the dependence on $W,d$ in the limsup.

We next bound the number $m$ of cells meeting $U\ge\lambda$.
The fourth integral of $U$ is $\ll M^{-2+o(1)}$ by Cauchy's
inequality at each nonzero difference of squares, using the divisor
bound, and the given norm at zero. For the square of the normalized
polynomial, the sum of the squared suprema over cells is bounded
by $H$ times its squared two-norm plus twice its two-norm times
its derivative two-norm. Parseval thus gives $m\le\lambda^{-4}L^{o(1)}$.
If $\lambda\ge L^{-.14}$ then $m\le L^{.58}$. Choose a peak in
each cell. The Gram matrix $G$ of the normalized quadratic phase
rows at these points satisfies $m\lambda^2\le\|G\|_{\op}$.

Here is the quadratic sum bound used twice below. For
$\alpha=a/q+\beta$, $(a,q)=1$, $q\le M$, $|\beta|\le1/(qM)$,
\begin{equation}\label{quad}
 M^{-1}\left|\sum_{n\le M}e(n^2\alpha)\right|
 \ll (q(1+M^2|\beta|))^{-1/2}+M^{-1/2}\log(2M).
\end{equation}
Expand $e(an^2/q)$ on $\Z/q\Z$. Squaring and summing the inner
linear phase bounds each coefficient by $\sqrt{2/q}$.
For centered residues $|b|>4$ the derivative of $\beta x^2+bx/q$
stays at distance $\gg |b|/q$ from integers, so the first derivative
test costs $O(q/|b|)$. For the remaining boundedly many terms
use the trivial bound or the second derivative bound
$O(M\sqrt{|\beta|}+|\beta|^{-1/2})$.
This proves \eqref{quad}. Dirichlet approximation now gives
$|G_{ij}|^2\ll D_{ij}+1/m$. Cauchy applied to unit test vectors gives
$\|G\|_{\op}^2\le m\|(|G_{ij}|^2)_{ij}\|_{\op}$. Hence
\[
 m\ll\lambda^{-4/.82}.
\]
On dyadic levels between $L^{-.14}$ and $\eta$ this gives a cost
$O_{W,d}(\lambda^{5/41})$ per level. Split at a fixed small level,
take limsup on the finitely many larger levels with absolute
constants and then let the splitting level decrease to zero.

\subsection*{The smaller peaks}
We give the extra compression argument since the total mass can
be of order $L$. In a block of length $H$, let $D_i(x)$ indicate
that $W(x+Ki)+b$ avoids divisibility by every prime between
$H^{2000}$ and $\exp(L^{.95})$. Let $\delta_0$ be the product
of $1-1/p$ over these primes, so $\delta_0\ll L^{-.95}\log L$
by Mertens' theorem. For at most $400$ distinct indices the
joint moment of the $D_i$ differs from that for independent
Bernoulli variables of mean $\delta_0$ by $O(H^{-1900})$.
Indeed each prime excludes distinct classes for large $X$.
Bonferroni at adjacent orders near $C\log H$ incurs boundary error
$X^{-1+o(1)}$ and model error at most
$(e\sum_p400/p\,/(C\log H))^{C\log H}$, with $e$ here Euler's
number. Choose $C$ large and use $\sum_{n>H^{2000}}n^{-2}\ll H^{-2000}$.
Repeated powers reduce to one occurrence.

For a union $S$ of cells let $S^+$ enlarge it by one cell on each
side, $v=|S^+|$, and $T_0=(\int_{S^+} e((j-i)u)\dd u)_{ij}$.
It is a positive contraction. For $B_i=T_0^{1/2}e_ie_i^*T_0^{1/2}$
we have $\sum B_i^2=vT_0$. If $Y_i$ are independent centered
Bernoulli variables as above, $Z=\sum Y_iB_i$, then
$\E\tr Z^{2k}\le C_k H v^k$. To see this, replace $Y_i$ by an
independent copy, giving $Z_i'$. By exchangeability the moment is
\[
 \tfrac12\sum_i\E (Y_i-Y_i')^2
 \sum_{j=0}^{2k-2}\tr(B_i Z^j B_i (Z_i')^{2k-2-j}).
\]
In eigenbases of the two matrices bound each product of powers by
the weighted arithmetic mean of their absolute $(2k-2)$th powers.
Summing squared matrix entries and using exchangeability bounds this
by $(2k-1)v\E\tr Z^{2k-2}$, with the case $k=1$ immediate.
For $k=200$, replacing the variables by $D_i-\delta_0$ costs at most
$O(H^{401-1900})$ by expansion. Except for a proportion
$O(H^{-3})$ of $x$, the compression of $T_0$ to the allowed
coordinates therefore has norm $\le\delta_0+H^{.01}\sqrt v$,
by Markov and the equality of the two squared operator norms
for a matrix and its adjoint.

The same block integral as above, now without sampling offsets,
gives $\sigma_d(S)\ll_{W,d} L(\delta_0+H^{.01}\sqrt v)+L^2H^{-3}$
since $\sum g^2\ll_W H_bL$ and $\|g\|_\infty\le L$.
For $L^{-.72}\le U<L^{-.14}$ and
$L^{-1.04}\le U<L^{-.72}$ use the crude fourth moment cell count
at the lower endpoints. The respective enlarged measures are
$\le L^{-2.12+o(1)}$ and $\le L^{-.84+o(1)}$.
Multiplication by the upper endpoints gives $o(1)$ in each case.
Below $L^{-1.04}$ use the total mass. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition \ref{sync}]
Choose auxiliary integers $T_1,R_1$ and $d_i=\lcm(1,\ldots,T_1)^i$
for $1\le i\le R_1$, and require $w\ge T_1$. At the largest dilation,
for each ordering keep the preimage of the cells of mass at least
$\tau>0$. Their number and total mass are bounded by constants
depending only on $\tau$, by taking a sufficiently large fixed $m$
in Lemma \ref{cells}. At any earlier dilation every cell of the
discarded measure has mass $\le3\tau$, since multiplication by
$(d_{R_1}/d_i)^2$ takes its image into an arc of at most one final
cell length. By duality the normalized $\ell^2$ norm over $j\le J/d_i$
of the discarded Fourier coefficients sampled at $AWd_i^2j^2$
has limsup $\ll\eta^{5/41}+\tau\eta^{-4/.82}$.
For any submeasure the corresponding norm is absolutely bounded
in the limit, by the same proof at $\eta=1/2$ using the cell bound.
The retained measure contains mass $\gg1$ at $\|\alpha\|\le .001/H_b$,
by the prime number theorem in the fixed progression and projection
onto the central direction, provided the two cells meeting zero
are retained. Both have this lower bound by symmetry.

Let $P_M(u)=M^{-1}\sum_{j\le M}2(j/M)(1-(j/M)^2)e(j^2u)$.
For every $\alpha$,
\[
 R_1^{-1}\sum_i\Re P_{\lfloor J/d_i\rfloor}(d_i^2\alpha)
       \ge -O(T_1^{-1/2})-1/R_1-o(1).
\]
In fact \eqref{quad} with partial summation gives the same bound
for the weighted sum with a changed constant (apply the derivative
estimates to every prefix). The only problematic approximations
have $q\le T_1$, $|\beta|\le T_1/M^2$. At $q=1$ the real integral
is $\int_0^1(1-v)\cos(2\pi M^2\beta v)\dd v\ge0$, with Riemann
sum error $o(1)$. A denominator $2\le q\le T_1$ can occur only
once, since later dilations clear it and stay within $T_1/M^2$
of zero at the new scale.

Integrate this inequality at $\alpha=W(28800u+16200v)$ against
the product of the two retained measures. On the central rectangle
each real kernel is at least $1/3$ for large $X$. Thus the mean
of the weighted products of the retained coefficients has a positive
absolute lower bound, by choosing $\eta$, then $\tau$ small and
then $T_1,R_1$ large. The two discarded terms cost arbitrarily
little by Cauchy and the preceding $\ell^2$ estimates. The full
coefficients are $C_A(d_i j)$ by orthogonality. Since these are
nonnegative, returning to all $j\le J$ gives
$\E_j C_{28800}(j)C_{16200}(j)\gg1$ with absolute constant.
Finally Lemma \ref{local} bounds each $C_A(j)$ by
$O(\prod_{p\mid j}(1+2/p))+o_W(1)$. Its fourth moment is bounded
absolutely by expanding the product and summing $O(1)^{\omega(d)}/d^2$.
Discarding either small factor and using Cauchy on the rest proves
the assertion.
\end{proof}
\section{A reflected weight on the square graph}\label{sec:trace}
The following two estimates allow the third coordinate to depend
on both endpoints of the pair. All averages over $j$ run from $1$
to $J$.
\begin{prop}\label{reflect}
There are absolute $c_1,c_2>0$ and a fixed $W$ such that for every
sufficiently large $X$ and every even $N$ in the interval, at least
$c_1J$ common indices satisfy $(F_j*T)(y)\ge c_2X$ in both orderings.
Moreover for primitive $\chi$ with $r=\cond\chi\le X^{.805}$ tending
to infinity, and any $|u(n)|\le1$ independent of $j$,
\[
     \E_j\left|\sum_n F_j(n)u(n)T(y-n)\chi(y-n)\right|=o_W(X).
\]
The second assertion holds for either ordering separately.
\end{prop}
\begin{proof}
In $x$ coordinates use the edge weight $B_0(m)=\rho_W T(m)-1$
or $\rho_W T(m)\chi(m)$. We bound
\[
 \E_j\left|H_b^{-1}\sum_x g(x)u(Wx+b)g(x-AWj^2)
           B_0(N-Wx-b-BW^2j^2)\right|
\]
by $O(w^{-1/18})+o_W(1)$ in the first case, and $o_W(1)$ in the
second. In the first take $u=1$. This suffices by
Proposition \ref{sync} and Markov's inequality, choosing $w$ once.
The normalization converting back to a sum is $H_b/\rho_W^3$.

\subsection*{Translation and the trace}
Write $Y=J^2$ and let $z$ range from $\min I_b-2AWY$ to $\max I_b$.
For $0\le s<Y$, $0\le t<2Y$, $t-s=j^2$, put $v_t=V_b(z+AWt)$ and set
\[
 b_{st}(z)=N-Wz-b+BW^2s-(A+B)W^2t,
 \qquad K_z(s,t)=J^{-1}\sqrt{v_sv_t}\,h_jB_0(b_{st}(z)),
\]
and set other entries to zero. Choose $|h_j|\le1$ to align the
sums. Pair $K_z$ against $g(z+AWs)/\sqrt{v_s}$ and
$g(z+AWt)u(W(z+AWt)+b)/\sqrt{v_t}$, with zero quotients at zero.
Every $(x,j)$ occurs exactly $Y$ times via $x=z+AWt$.
The second moment of $Y^{-1}\sum_{t<2Y}v_t$ is absolutely bounded
in the limit as in Lemma \ref{cells}. H\"older therefore bounds the
displayed average by a constant times
\begin{equation}\label{trace}
   \left(H_b^{-1}\sum_z\tr((K_zK_z^*)^9)\right)^{1/18}.
\end{equation}

\subsection*{Repeated vertices and repeated edge roots}
Identify equal integer positions even across the row and column
sets of a closed walk. The resulting connected simple graph has
$v$ vertices, $e_0$ distinct edges and cycle rank $r_0=e_0-v+1$.
Orient each edge from smaller to larger. Write $a=A/1800$,
$b_1=B/1800$, so $\{a,b_1\}=\{9,16\}$. The edge coordinate $u_e$
satisfies $-b_1s+25t-au_e=0$. If there are $e_0-c$ distinct edge
coordinates and their identifications impose $h$ independent linear
constraints on the vertices, then $c\le h+r_0$. Indeed the full
system has rank $e_0-c+h$, while reduction modulo $2$ if $a=16$,
or modulo $3$ if $a=9$, contains the incidence matrix up to a unit.
Also $h=0$ implies $c=0$. Vertex and edge roots are separated by
$N+O_W(L^5)$ in the variable $Wz+b$.

Modulo translation, the squared edge lengths have dimension
$k=v-1-h$ since tree differences determine the positions. Thus there
are $O(YJ^k)$ choices. If a dependent coordinate uses at least two
basis coordinates, the corresponding relation has two terms of
the same sign. Fixing the other labels, including those in the
relation outside this pair, leaves $a_1x^2+a_2y^2=t$ with fixed
positive integral coefficients. For $0<t\ll J^2$ the number of
solutions is $O(J^{1/20})$ by the divisor bound on ideals of norm
$a_1t$ in $\mathbb Q(\sqrt{-a_1a_2})$ and finiteness of its units.
This saves $J^{1-1/20}$, since the relation used only $k+1$ labels.
Otherwise all coordinates are proportional to individual basis
coordinates. Each nonbridge belongs to a class of size at least
two by summing differences around a cycle. There are at most
$2(e_0-k)$ nonbridges, and each bridge is traversed at least twice,
so $18\ge2k$.

By Lemma \ref{local}, each expanded walk costs
$O_W(L^{36-v-e_0+c+o(1)})$ before the factor $J^{-18}$.
Deleting a factor never increases the repetition exponent. Thus
the exponent of $L$ before the extra saving is
\[
 v/2-11/2-r_0+c-5h/2.
\]
In the proportional case this is at most $-1/2-h$.
In the other case subtract $19/8$. If $h\ge1$ use $v\le18$ and
$c\le h+r_0$ to get a negative exponent. If $h=0$ use $c=0$
and $r_0\ge1$. Only $v=e_0=18$ remains, necessarily a simple cycle.

\subsection*{Averages on the simple cycle}
Order the edges along the cycle, write $x_i=j_i^2$ and
$Q=\sum_{i=1}^{18}\epsilon_i x_i=0$ for closure, with signs
$\epsilon_i=\pm1$. The number of solutions on any eight labels
with any right side is $O(J^6)$. Indeed it is bounded by the eighth
integral of the quadratic sum. Jacobi's four-square formula bounds
this by $64\sum_{n\le4J^2}\sigma_1(n)^2\ll J^6$ by expanding
$\sigma_1(n)=n\sum_{d\mid n}d^{-1}$ and using
$\sum_{a,b\ge1}(ab[a,b])^{-1}<\infty$.
Hence normalized counting with factor $J^{-16}$ on closed labels
has bounded mass. The $O(Y)$ choices of starting point are covered
by the trace normalization.

Each difference of roots is a constant $0$ or $\pm N$ plus
$1800W^2$ times a linear combination of the $x_i$.
Along an arc of the cycle the coefficients divided by $\epsilon_i$
are, up to overall sign, $0,a$ except at most two endpoint edges:
a vertex has coordinate $a t$, and an edge has coordinate
$25t-b_1s$. Its increment relative to the departure vertex has
ratio $25$ or $-b_1$. Subtract a multiple of $Q$ to eliminate
at least eight equal ratios. A nonzero coefficient remains, since
a vertex-to-vertex arc is proper and nonempty, and an endpoint
edge has an exceptional ratio. Its absolute value before scaling
is $9,16$ or $25$. Thus after fixing nine of the ten remaining
labels the difference has form $\Delta=Cj^2+D$, $C$ a unit for $p>w$.

For each fixed $C_0$ the normalized sum over the simple cycles of
\begin{equation}\label{collision}
 \prod_{\substack{p>w\\p\mid\Delta}}(1+C_0/p)-1
\end{equation}
is $O_{C_0}(1/w)+o_W(1)$ for nonzero differences, and likewise
with the product raised to any fixed positive integer power.
Indeed discard the eight eliminated labels at cost $O(J^6)$.
For primes $p>\sqrt J$ the sum of reciprocals is
$O_W(L/(\sqrt J\log J))=o_W(1)$. For smaller primes expand the
product. A squarefree modulus $m\le J$ has divisibility probability
$\le2\cdot2^{\omega(m)}/m$ on the independent box. Summing up
to $\sqrt J$ gives $O(1/w)$ after deleting the constant term.
Every larger product contains a divisor in $(\sqrt J,J]$ formed
by successively adjoining its primes. The remaining weight is
$L^{o(1)}$ pointwise, hence the tail is
$\ll L^{o(1)}\sum_{m>\sqrt J}(2C_0)^{\omega(m)}m^{-2}=o(1)$.
This proves \eqref{collision} with the asserted averaging convention.

For any subset of the roots the product of its $\beta_p$ for $p>w$
differs from one in absolute mean by $O(1/w)+o_W(1)$ and has bounded
second moment. Indeed each factor is $1+O(p^{-2})$ away from
collisions and $1+O(1/p)$ otherwise. Use \eqref{collision} and the
arithmetic-geometric mean inequality on the finitely many products.
In the centered trace the constants cancel by inclusion-exclusion
over the eighteen edges. The label weights are unchanged in this
expansion. This proves the first bound.

\subsection*{A growing conductor}
Take a largest prime power $p^k\parallel r$, necessarily tending to
infinity. The other local factors in Lemma \ref{local} have product
of moduli at most twice the full untwisted singular product since
$\beta_p\ge1/2$ for $p>w$. Write the edge forms as $d_i-Wz$.
When $p\to\infty$, except on mass $O(1/p+1/J)$, all $d_i$
are distinct modulo $p$, by the same eight-label elimination.
If $k=1$, the multiplicative Weil bound \cite[Theorem 5.41]{finite}
gives $|\gamma_p|\ll p^{-1/2}$. Indeed replace inverse characters
by powers one less than the order. A simple or inverse root
prevents a perfect power, there are at most eighteen distinct roots,
and vertex exclusions delete at most eighteen classes.

For $k\ge2$ put $h_1=\lfloor k/2\rfloor$. On $1+p^{k-h_1}v$ the
primitive local character equals $e(uv/p^{h_1})$ for a unit $u$,
by the group law and primitivity. Translating the complete mean
by $p^{k-h_1}v$ leaves only
\[
 p^{h_1}\mid G(z),\qquad
 G(z)=W\sum_i \sigma_i\prod_{j\ne i}(d_j-Wz),
\]
where $\sigma_i=\pm1$ according to conjugation. Nonunit edge
terms already vanish. A polynomial of degree at most $b_0\ge1$
with a unit coefficient has roots modulo $p^a$ in at most $b_0$
classes modulo $p^{\lceil a/b_0\rceil}$: otherwise interpolate at
$b_0+1$ representatives, whose Lagrange denominators have valuation
$<a$. For $p\to\infty$ and distinct roots, evaluation at $d_1/W$
gives a unit, so the surviving fraction is $O(1/p)$.
If $p$ stays bounded, $k\to\infty$. Outside mass
$O(p^{-k/400}+J^{-1})$, all $v_p(d_i-d_1)$ for $i>1$ are
$\le O_W(1)+k/200$, by the quadratic version of the root bound
applied after the same elimination (divide out the coefficient
content first). Since
\[
 W^{17}G(d_1/W)=\sigma_1W^{18}\prod_{i>1}(d_i-d_1),
\]
the content valuation is $\le O_W(1)+17k/200$. Applying the
root bound after division gives $o_W(1)$ again. These two cases
cover all sequences by passage to subsequences. Cauchy and the
bounded second moment of the singular product dispose of the
exceptional labels. Equation \eqref{trace} proves the proposition.
\end{proof}

\section{The minorant and its main term}\label{sec:minor}
Set $\theta=25/128$ and let $H(n)$ indicate that all prime factors
of $n$ exceed $X^\theta$, including $H(1)=1$. Define
\begin{align}
 \F(n)&=w_0(n/X)\log n\,(2H-H\star H/2)(n),\notag\\
 R_h(n)&=\frac{w_0(n/X)\log n}{h!}
 \sum_{\substack{p_1\cdots p_h=n\\p_i>X^\theta}}1,\quad
 b_h=2^{h-1}-2\quad(3\le h\le5).\label{minor}
\end{align}
Here and below $p_i$ are primes, ordered with repetition allowed.
For squarefree rough $n$ the coefficient at $h=1,\ldots,5$ is
$1,0,-2,-6,-14$ since every divisor and its complement are rough.
For nonrough $n$ both terms vanish. Since $6\theta>1$,
\begin{equation}\label{error}
 \F=w_0(\cdot/X)\Lambda-\sum_{h=3}^5 b_hR_h+E_0,\quad
 \|E_0\|_\infty\ll L,\quad |\supp E_0|\ll X^{1-\theta}+\sqrt X L .
\end{equation}
The possible errors are prime powers and multiples of squares of
primes above $X^\theta$. Thus $(F_j*f)(y)\ge(F_j*\F)(y)-o(X)$
uniformly, by $\|F_j\|_\infty\le L^2$.

For $v\ge h$ put
\[
 \Gamma_h(v)=\frac1{h!}\int_{\substack{x_i\ge1/v\\\sum x_i=1}}
      \frac{\dd x_1\cdots\dd x_{h-1}}{x_1\cdots x_h},
 \qquad \Gamma_1(v)=1\quad(v\ge1).
\]
Use zero below $h$. Selecting the smallest coordinate $u$ and
rescaling the others by $1-u$ gives, on setting $z=(1-u)/u$,
$\Gamma_h(v)=\int_{h-1}^{v-1}\Gamma_{h-1}(z)\dd z/z$.
Write $\gamma_h=\Gamma_h(128/25)$. We need
\begin{equation}\label{retained}
                    1-\sum_{h=3}^5 b_h\gamma_h>.003 .
\end{equation}
Here is a reproducible integer bound. Use grid $1/M=10^{-4}$
and scale $A_0=10^{18}$. Start the first row at $A_0$ for indices
$j\ge M$. In row $h\ge2$ start at zero through $hM$ and for
$j>hM$ add $\lceil U_{h-1}(j-M)/(j-M-1)\rceil$ to the preceding
entry. Monotonicity of the numerator and the reciprocal denominator
in opposite directions gives an upper bound on each cell.
At $j=51200$ the last three upper bounds are
\[
 439188973613556462,\quad 19658436946277296,\quad 329381784698 .
\]
The remaining numerator is at least $3666819750237528$.
This calculation concerns the model coefficient only.

\section{Characters and Mellin coefficients}\label{sec:mellin}
Fix $s\ge1$ and $0<\eps<.01$. We use the following scales:
\begin{align*}
 a&=\theta+\eps/32,\quad a'=\theta+\eps/16,\quad b_*=\theta+\eps/2,
 \quad \xi=\eps/64,\quad \kappa=\eps/100,\\
 J_0&=L/t_0^{.10},\qquad J_1=L/t_0^{.25},\qquad
 \log S=L/t_0^{.17},\qquad u=.805 .
\end{align*}
Given $D\in\mathbb N$, $T_0\ge1$, $DT_0\le X^{1-\theta-3\eps/4}$,
call a primitive character of conductor $r$ with ordinate $t$
compatible if
\[
                  r/(r,D)\le X^\kappa,\qquad 1+|t|\le T_0 X^\kappa .
\]
For discrete ordinates $t_j=\pi j/2$ use $j$ in the second inequality.
For compatible pairs $\chi,\chi'$ with ordinates $t,t'$ we have
\begin{equation}\label{compat}
 r(1+|t|)\ll X^{1-\theta-.73\eps},\quad
 \cond(\chi\bar\chi')(1+|t-t'|)\ll X^{1-\theta-.72\eps}.
\end{equation}
Indeed the two conductors divide $Dd,Dd'$ with $d,d'\le X^\kappa$.
Both right sides are $O(X^u)$.

Let $c^{(h)}_{\chi j}=(4X)^{-1}\sum_n R_h(n)\chi(n)(n/X)^{-it_j}$.
Define $\mathcal L_h$ to be the compatible indices with
$|c^{(h)}_{\chi j}|\ge e^{-J_0}$.
Let $\mathcal Z$ consist of compatible nontrivial zeros
$\rho=\beta+i\gamma$ of $L(s,\chi)$, counted with multiplicity,
with $u_\rho=(1-\beta)L\le J_0$. Include conductor one.
Fix a smooth $V_1$ supported in $(.30,.78)$ and equal to one on
$\supp w_0$, and put $V_2(v)=V_1(v)/v$. Our real model is
\begin{align}
 B_\Lambda(n)&=w_0(n/X)T(n)
       \left(1-\sum_{\mathcal Z}\bar\chi(n)n^{\rho-1}\right),\notag\\
 B_h(n)&=V_2(n/X)T(n)\sum_{\mathcal L_h} c^{(h)}_{\chi j}
                         \bar\chi(n)(n/X)^{it_j},\notag\\
 B_*(n)&=B_\Lambda(n)-\sum_{h=3}^5 b_hB_h(n).\label{model}
\end{align}
All selections respect conjugation. In formulas with $j$ a Mellin
index it is unrelated to the shift index in $F_j$.

\subsection{Two elementary estimates}
For coefficients on $Y<n\le CY$ and $U\ge1$,
\begin{equation}\label{mv}
 \sum_{\chi\bmod r}\sum_{|j|\le U}
 \left|\sum a_n\chi(n)n^{-it_j}\right|^2
       \ll_C (Y+rU)\sum |a_n|^2 .
\end{equation}
Split into fixed-ratio intervals with logarithmic length less than
two. On the circle of length four place intervals of length
$\delta=1/(10U)$ at $\log(n/Y)$ with weights $a_n\chi(n)$.
Their common Fourier multiplier has modulus $\gg\delta$ in the
range used. At each point orthogonality and Cauchy within classes
cost $O(Y\delta+r)$, since the contributing integers occupy an
interval of length $O(Y\delta)$. Integrate and apply Parseval.

We shall also use a short nonnegative upper sieve. For $5<p\le
z=X^{.00001}$ forbid at most three classes, with any subset of
these primes allowed to be omitted. In the block
$(z^{\exp(-i-1)},z^{\exp(-i)}]$ let $n_i$ count hits and set
\begin{equation}\label{brun}
 S_0=\prod_{i\ge0}\sum_{a_0=0}^{4+2i}(-1)^{a_0}\binom{n_i}{a_0}.
\end{equation}
It majorizes the no-hit indicator by Bonferroni. Its expansion
has moduli and total absolute coefficients $\le X^{.00012+o(1)}$
since $\sum(4+2i)e^{-i}<12$. In a complete period the mean is
at most a constant times the product of the no-hit probabilities.
Indeed in each block the sum of probabilities is bounded by
Mertens' theorem, so the block no-hit probability is bounded below,
and the truncation error is $\le C^{5+2i}/(5+2i)!$.
The same proof works for probabilities at most $1/2$ with bounded
block sums.

\begin{lem}\label{ellone}
For $3\le h\le5$ one has $\sum_{\mathcal L_h}|c^{(h)}_{\chi j}|\ll1$.
For a fixed primitive character and fixed $j$,
\[
 c^{(h)}_{\chi j}\longrightarrow
 \ind_{r=1}\frac{\gamma_h}{4}\int_0^\infty w_0(v)v^{-it_j}\dd v .
\]
For fixed $r$ the coefficients tend to zero if
$|j|\to\infty$ and $|j|\le X^{.81}$.
\end{lem}
\begin{proof}
For $X^{.33}\le Y\le X^{.68}$ and bounded $a_n$ supported on
products of at most three primes above $X^\theta$, consider
$P=(L/Y)\sum_{Y<n\le2Y}a_n\chi(n)n^{-it_j}$.
On any set of at most $X^{.001}$ compatible indices,
$\sum |P|^2\ll1$. To see this take a nonnegative smooth majorant
$\Phi$ of the interval $[1,2]$ supported in $(1/2,3)$ and weight
$V'=L\Phi(n/Y)S_0(n)$ with only the zero class forbidden at each prime.
In the inner product $Y^{-1}\sum_n$ take the vectors
$\sqrt{V'}\bar\chi(n)n^{it_j}$. For their Gram entries remove
extra coprimality in the quotient character by M\"obius inversion
and expand $S_0$. For the primitive quotient $\psi_1$ of conductor $q$
and difference $t$ use
\begin{align*}
 \sum_m\Phi(m/Y')\psi_1(m)m^{it}
 &=\ind_{q=1}(Y')^{1+it}\int\Phi(v)v^{it}\dd v\\
 &\quad+O_\eta((Y')^{1/2}(q(2+|t|))^{3/16+\eta}).
\end{align*}
This follows by Mellin inversion to the critical line and the
Heath-Brown hybrid estimate as stated in \cite[(3.1)]{pintz}.
Here $Y'=Y/d$ after enforcing $d\mid n$.
With $\eta=.001$ the normalized error per entry is at most
$X^{-.33/2+.805(3/16+.001)+.00012+o(1)}\ll X^{-.01}$.
The main term is confined to the same character, with absolute
row sum $O(1)$ by rapid decay and $L\E_{\rm per}S_0\ll1$.
Here $\E_{\rm per}$ denotes complete-period average. The test vector
$La_n/\sqrt{V'}$ has norm $O(1)$ since $O(Y/L)$ integers are
in its support, by fixing all but one prime and summing reciprocals.
This proves the asserted Bessel bound.

For $h=4,5$ split the ordered primes into the first two and the rest.
For $h=3$ single out a prime in the largest dyadic bin, resolving
ties by index. Once that bin is fixed the bounds on the other two
primes are internal to their group. The two product lengths lie
in the range just proved, since the single prime has size
$\gg X^{1/3}$ and each group of two or more has size $\gg X^{2\theta}$.
There are $O(L)$ pairs of dyadic product bins, with product of lengths
$\asymp X$. Group coefficients are bounded by $3!$.
Separate $w_0(n/X)\log n/L$ by Fourier inversion in $\log(n/X)$,
with bounded integral of the absolute kernel. Each box costs
$O(1/L)$ times an integral of products of two normalized $P$'s.
Cauchy proves the $\ell^1$ bound on any such sparse set.
If $\mathcal L_h$ contained $\lfloor X^{.001}\rfloor$ indices,
their contribution alone would diverge. Hence the bound applies
to the full selection.

For a fixed conductor and smooth $\Phi$ the prime sum at length
$Y\gg X^\theta$ with twist $\chi(p)p^{-it}$, $|t|\le2X^{.81}$,
equals its principal integral against $\dd v/\log v$ with error
$o_r(Y/\log Y)$ uniformly. Indeed apply Mellin inversion to
$\Lambda$ with the twist. Up to height $X^2$ the zero-free region
of Khale \cite[Theorem 1.1]{khale}, and compactness at bounded
height for fixed $r$, give $(1-\beta)\log Y\gg_r (L/l)^{1/3}$.
The Mellin transform decays rapidly in $\gamma-t$ and the local
zero count is $O_r(L)$ there. The same contour justification as in
Section \ref{sec:match} applies, with the ordinate translated by $t$.
Remove powers and divide by $\log v$ on the smooth support.
Sharp subintervals follow by smooth approximation on a fixed mesh,
bounding endpoint errors by the prime number theorem before refining
the mesh. For the product sum split all primes into dyadic bins.
There are $O(L^{h-1})$ bins with cost $O(L^{1-h})$ each.
The same log Fourier inversion allows bounded additional frequencies
and then an arbitrarily small tail. Thus large $|j|$ gives zero
in the limit by decay of the principal integral. For fixed $j$
substitute $p_i=X^{x_i}$ for $i<h$ and $p_h=X^{1-\sum x_i}v$
in the principal integral. The density after removing $w_0(v)v^{-it_j}$
and the normalization $1/(4h!)$ becomes
\[
 \frac{1+\log(v)/L}{x_1\cdots x_{h-1}(1-\sum x_i+\log(v)/L)} .
\]
All denominator factors are at least $\theta$ on the domain.
Dominated convergence gives the stated simplex integral.
\end{proof}

\subsection{A small saving below the second moment}
We require a different estimate when all the indices have the
same conductor $r$ and $|j|\le U$ with $r(1+U)\ll X^u$.
\begin{lem}\label{tiny}
For $\sigma=10^{-5}$, each $3\le h\le5$ satisfies
$\sum_{\chi\bmod r}^{*}\sum_{|j|\le U}|c^{(h)}_{\chi j}|^{2-\sigma}
\ll L^C$, uniformly in this range.
\end{lem}
\begin{proof}
First, for $Y=X^y$, $.66\le y\le1$, and bounded coefficients on
$(Y,CY]$, the number of these indices at which
$|Y^{-1}\sum a_n\chi(n)n^{-it_j}|\ge V$ is
\begin{equation}\label{ten}
 \ll V^{-2}+X^{u+o(1)}Y^{-5}V^{-20}.
\end{equation}
Use the same Gram argument with a smooth majorant alone and no
factor $L$. For a fixed row the main terms have bounded absolute
sum. The remaining entries have sum of tenth powers
$\ll X^{u+o(1)}Y^{-5}$ as follows.
Write $q\mid r$ for the primitive quotient conductor, $\psi_1$
for the quotient, $t$ for the ordinate difference, and $d\mid r$
for a divisor from removing extra coprimality, $(d,q)=1$.
Poisson summation gives, up to phases, the nonzero frequencies
\[
 \frac1{d\sqrt q}\sum_{k\ne0}\bar\psi_1(k)
          \int\Phi(v)v^{it}e(-kYv/(dq))\dd v.
\]
The zero frequency occurs only for $q=1$ and after summing $d$
gives the asserted diagonal main term. Fix $d,q$ and
$U_1\le 1+|t|<2U_1$, $D_1=qU_1\ll X^u$.
For a fixed row, $\chi'$ is determined by $\psi_1$, and each
difference $t$ occurs at most once per $\psi_1$.
For either sign in a bin $K\le|k|<2K$ retain only
$K\ll X^\eta dD_1/Y$ by integration by parts, for any fixed $\eta>0$.
Set $z'=|k|/K$ and change $v$ to $v'/z'$.
After removing $(z')^{-it}$ the amplitude and its first two
$z'$ derivatives are $O(U_1^{-1/2})$ by the second derivative
test in $v'$ (use the trivial bound for bounded $U_1$).
A smooth extension in $z'$ and Fourier inversion thus give
a common integrable envelope $O(U_1^{-1/2}(1+|x|)^{-2})$.
By Minkowski it suffices to estimate the tenth moment of
$\sum_{K\le k<2K}\bar\psi_1(k)k^{-it}e(xk/K)$ uniformly in $x$.
Apply \eqref{mv} to the fifth power, whose coefficients are
$\ll\tau_5(n)=X^{o(1)}$. Including normalization, the cost is
\[
 X^{o(1)}\frac{(K^5+D_1)K^5}{d^{10}D_1^5}
 \ll X^{10\eta+o(1)}
       (D_1^5/Y^{10}+D_1/(d^5Y^5)).
\]
Since $4u<5\cdot .66$, summing bins and divisors and taking
$\eta$ arbitrarily small proves the claimed tenth moment bound.
For $R_*$ hits we obtain
$R_*V^2\ll1+R_*^{9/10}X^{u/10+o(1)}Y^{-1/2}$, proving \eqref{ten}.

Split the $h$ primes separately into dyadic bins $Y_i=X^{x_i}$,
where $x_i\ge\theta-O(1/L)$ and $\sum x_i=1+O(1/L)$.
After the same smooth separation it suffices, with powers of $L$
allowed, to bound the $(2-\sigma)$ moment of the product of
$P_i=Y_i^{-1}\sum_{Y_i<p\le2Y_i}a_{i,p}\chi(p)p^{-it_j}$,
$|a_{i,p}|\le1$. Discard indices with any factor $\le X^{-1}$
in modulus at bounded cost, and use dyadic ranges
$|P_i|\asymp X^{-\alpha_i}$, $0\le\alpha_i\le1$.
Write $A_0=\sum\alpha_i$. By \eqref{mv} on all factors except $i$,
with bounded multiplicities,
\[
 R_*\ll X^{2(A_0-\alpha_i)+(u-1+x_i)_+}.
\]
This suffices if $2\alpha_i\ge (u-1+x_i)_++ .0003$ for any $i$.
Otherwise $2\alpha_i<u-1+x_i+.0003$ for all $i$.
Apply the smooth Gram argument to $P_i^3$. At length $Y_i^3$ the
nonprincipal error per entry is $O(X^{-3x_i+u/2+o(1)})$, by the
same Poisson formula (sum the $O(X^\eta dD_1/Y_i^3)$ terms
trivially after the second derivative estimate). The coefficients
are bounded by six. Thus
\[
 R_*X^{-6\alpha_i}\ll1+R_*X^{-3x_i+u/2+o(1)} .
\]
The second term is absorbed since $3-7u/2-.0009>.18$.
This yields $R_*\ll X^{6\min\alpha_i}$, enough if $h\ge4$
or if $\min\alpha_i\le.332 A_0$.
In the remaining three-factor case $A_0<.209$ by summation.
The two longest factors have product length $X^y$ with
$y\ge2/3-O(1/L)$ and combined exponent $\le.668A_0$.
Apply \eqref{ten} to their product. The first exponent is
$\le1.336A_0$, and the second minus $2A_0$ is at most
$(20\cdot.668-2)\cdot.209+.805-10/3+o(1)<-.15$.
Each amplitude box therefore costs $O(1)$, proving the lemma.
\end{proof}

\section{Testing the model on two actual primes}\label{sec:positive}
We now prove that on at least $c_1J/2$ common indices one has
\begin{equation}\label{positive}
                 (F_j*B_*)(y)\ge c_2 X/500
\end{equation}
in both orderings, uniformly for each allowed $D,T_0,N$.
The issue here is to avoid a factor $\sqrt L$ in passing from a
mean square to a first moment.

\subsection{Zeros in compatible families}
We specify the density inputs. For a family of primitive
characters of conductor $\le M$ with pairwise quotient conductors
$\le K$, let $Z(v,U)$ count distinct character-zero pairs with
$\beta\ge1-v$, $|\gamma|\le U$, $U\ge3$. By Pintz
\cite[Theorems 1 and 2, (2.9) and (2.11)]{pintz}, for small fixed
$\eta>0$ one has
\begin{align}
 Z(v,U)&\ll_\eta
 \left(M^{1/(1-2v)} K^{1/((1-2v)(1-4v))}
       U^{2/(1-4v)}\right)^{(3/4+\eta)v},\quad 0<v<1/5,\notag\\
 Z(v,U)&\ll_\eta (K^2(MU)^{3/4})^{(1+\eta)v},
                         \qquad 0<v<\eta^3 .\label{pintz}
\end{align}
For the scales here multiplicity costs $O(1+vL)$.
Indeed at $1+1/L+i\gamma$ the real parts of the nearby
$1/(s-\rho)$ are nonnegative, their sum is $O(L)$ by the local
logarithmic derivative formula and the Euler product, and each
copy contributes at least $L/(1+vL)$. The possible pole costs $O(L)$.

Let $\mathcal Z_n$ be any part of the layer $n\le u_\rho<n+1$
of $\mathcal Z$, $n\ge0$. For $q_{12}=\cond(\chi_1\bar\chi_2)$,
any fixed $C$ and some $c'>0$,
\begin{equation}\label{pairz}
 e^{-2n}\sum_{1,2\in\mathcal Z_n}
       C^{\omega(q_{12})}/q_{12}\ll_C e^{-c'n}.
\end{equation}
Indeed take $v=(n+1)/L=o(1)$, $M=DX^\kappa$,
$U=3T_0X^\kappa$, $K=DX^{2\kappa}$ in the first estimate.
Writing $x=\log D/L$, $t=\log T_0/L$, the count is at most
$O_\eta(n+2)$ times the exponential of
$(1.5(x+t)+3.75\kappa+O(\eta)+o(1))(n+1)$.
In particular $|\mathcal Z|\le\exp(O(J_0))$. For each first
character, partners with $q_{12}\le\exp(10(n+1))$ have mutual
quotient conductors $\le\exp(20(n+1))$. The second estimate
applies for sufficiently large $X$, giving the analogous exponent
$.75(x+t)+1.5\kappa+O(\eta)+o(1)$. Their sum is less than $1.84$
for small fixed $\eta$. For the other pairs use the first count
twice and $C^{\omega(q_{12})}/q_{12}\ll_C e^{-5(n+1)}$.
This proves \eqref{pairz}, including any exceptional real zero.

\subsection{A second moment with a divisibility condition}
Put $A_1=y$, $A_2=y-h$, $\Delta=A_1A_2(A_1-A_2)$ and
$\mathfrak S=\prod_{p\mid\Delta}(1+C/p)$ with a sufficiently
large absolute $C$. Write $\E_F g=X^{-1}\sum_m F_j(y-m)g(m)$.
Consider a sum
\[
 Z(m)=\sum_i a_i\bar\chi_i(m)(m/X)^{\beta_i-1+i t_i}
\]
of $X^{o(1)}$ compatible terms with bounded coefficients and
$1/2\le\beta_i\le1$. Define
\[
 A_Z=\sum_{i,i'}|a_i a_{i'}|
 \frac{C_1^{\omega(q_{ii'})}}{q_{ii'}}(1+|t_i-t_{i'}|)^{-2}
\]
for a sufficiently large fixed $C_1$.
\begin{lem}\label{mark}
For $p\le z=X^{.00001}$ prime,
\begin{align*}
 \E_F|TZ|^2&\ll\mathfrak S L A_Z+X^{-.19},\\
 \E_F\ind_{p\mid m}|TZ|^2&\ll\mathfrak S
           (\log p)^2 A_Z/(pL)+X^{-.19},\\
 \E_F|TZ|&\ll \mathfrak S\sqrt{A_Z}+X^{-.08}.
\end{align*}
With a fixed smooth compactly supported multiplier on $(0,\infty)$
in $m/X$, the ordinary squared two-norm of $TZ$ is
$\ll XL A'_Z+X^{.81}$, where $A'_Z$ keeps only terms
$\chi_i=\chi_{i'}$ in $A_Z$.
\end{lem}
\begin{proof}
Majorize $F_j(y-m)$ by $L^2\Phi(m/X)S_0(m)$ with a smooth
nonnegative cutoff covering the reflected interval. Use
\eqref{brun} with forbidden classes $A_1,A_2$ only at $p\nmid\Delta$.
For each pair of terms, after extracting its coefficient, the
smooth weight is $\Psi(v)=\Phi(v)v^{\beta_i+\beta_{i'}-2+i(t_i-t_{i'})}$.
For a single class modulo $b_0$ the twisted sum equals the complete
periodic mean of the class times the character product, multiplied
by $X\int\Psi$, with error
\[
                 O(X^{o(1)} b_0\sqrt{q_{ii'}(1+|t_i-t_{i'}|)}).
\]
Indeed remove extra unit conditions by divisors and rescale the
variable. The rescaled class has modulus $b'\mid b_0$. Its additive
expansion has coefficient one-norm one, and the primitive quotient
has Fourier coefficients bounded by $q_{ii'}^{-1/2}$.
Use Poisson on the common grid of denominator $q_{ii'}b'$.
With $U=1+|t_i-t_{i'}|$, the transform is $O(U^{-1/2})$ up to
frequency $O(U)$ by the second derivative test, and rapidly
decreasing beyond a sufficiently large multiple of $U$.
Summing nonzero frequencies proves the error, also when the grid
spacing exceeds $U$. The integral is $O(U^{-2})$ by integration by
parts in $\log v$.
Expanding $S_0,T^2$ and a possible mark gives combined modulus and
absolute coefficient cost at most $X^{.00426+o(1)}$ when multiplied
together. Thus after normalization \eqref{compat} gives error
$O(X^{-.19})$ even using $X^{.805}$ for the square root.

Condition in the complete mean on all $D_p=\ind_{p\mid m}$ for
involved primes. The function $T$ is then fixed. We claim that
\[
 L^2|\E_{\rm per}(S_0\bar\chi_i\chi_{i'}\mid(D_p))|
 \ll\mathfrak S \frac{C_1^{\omega(q_{ii'})}}{q_{ii'}}
                  \mathcal C,\quad
 \mathcal C=\prod_{5<p\le z,\ D_p=1}(1+C/p).
\]
A nonunit at a conductor prime gives zero. Otherwise the hit
probabilities are $2/(p-1)$ when $D_p=0$ and zero when $D_p=1$
at screened primes. In blocks without a quotient conductor prime
use the complete-mean argument for \eqref{brun}. A prime power of
exponent at least two in the primitive quotient gives zero by
averaging over lifts of a unit class. Each remaining quotient prime
must occur in the expansion, by character orthogonality. Each costs
at most $2/(p-1)$, and the other terms in that block cost a bounded
factor by the bounded sum of hit probabilities. Restoring the
no-hit probability costs another constant per affected block.
Finally $\prod_{5<p\le z}(1-2/(p-1))\asymp L^{-2}$, giving the claim.

For squarefree $b_0$ and $a(d)=\omega_0(\log d/\log R)$,
Ramanujan orthogonality gives
\[
 \E_{\rm per}\ind_{b_0\mid m}T(m)^2
 =\frac1{b_0}\sum_{(d,b_0)=1}\frac{\mu_M(d)^2}{\varphi(d)}
          \left|\sum_{v\mid b_0}\mu_M(v)a(dv)\right|^2.
\]
The inner sum is bounded by $\tau(b_0)$ and, if $p\mid b_0$,
by $O(\tau(b_0)\log p/L)$ by pairing $v,pv$.
Expand $\mathcal C$ over squarefree $e\mid m$ with weights
$C^{\omega(e)}/e$ and use $b_0=e$ or $[p,e]$. The sums of
$C^{\omega(e)}\tau(b_0)^2/(eb_0)$ are respectively $O(1)$ and
$O(1/p)$ by Euler products. Since $\sum_{d\le R}1/\varphi(d)\ll L$,
the first two assertions follow. Without the sieve the complete
mean is zero for distinct primitive characters by conditioning
on divisibility as above. Equal-character unit indicators may be
dropped in the nonnegative periodic mean, proving the last assertion.

For $\log 2/2\le g_0\le\log z$, additionally forbid zero up to
$e^{g_0}$ at the screened primes. The same sieve gives
$\E_F\ind_{P^-(m)>e^{g_0}}\ll\mathfrak S/g_0$ with $P^-$ the least
prime factor. Apply Cauchy first above $z$. Below $z$ use layers
$g_0<\log P^-(m)\le2g_0$, starting at $\log 2/2$ and doubling,
truncating the last layer. Summing the marked bound there gives
$O(\mathfrak S g_0^2 A_Z/L+X^{-.19}z)$ by Mertens' theorem.
The factors $\sqrt{g_0/L}$ from Cauchy sum to $O(1)$.
\end{proof}

\subsection{Positivity on a common set of indices}
We have $\E_j\mathfrak S\ll_W1$. Indeed $\Delta$ is a polynomial
in $j$ of degree six with fixed nonzero leading coefficient.
Use the proof of \eqref{collision} with six roots per prime
outside the fixed divisors of that coefficient.
For zeros with $u_\rho\ge H_0$ use Lemma \ref{mark} and
\eqref{pairz} layer by layer with $a_i=X^{\rho-1}$.
This gives an average absolute convolution cost
$\ll_W X e^{-c'H_0}+o_W(X)$ for some $c'>0$.
The ordinary squared norm with $w_0$ costs
$\ll XL e^{-c'H_0}+X^{.82}$, by the triangle inequality.
For bounded $H_0$ there are boundedly many remaining zeros and
their minimum conductor tends to infinity by the fixed-conductor
zero-free region used in Lemma \ref{ellone} (use the principal
character modulo three for $\zeta$). In the smooth power replace
$m=N-n-h'$ by $N-n$, at pointwise cost $O_W(X^{-.19+o(1)})$
including $T$, by \eqref{compat}. Leave the character unchanged.
Proposition \ref{reflect} now bounds each contribution by $o_W(X)$.
Let $H_0$ grow after taking the upper limit in $X$.

For $B_h$ the same argument applies to conductors tending to infinity,
using the uniform $\ell^1$ bound of Lemma \ref{ellone}, also moving
$V_2$ into the vertex test. More precisely, take conductors above
a cutoff, then let this cutoff tend to infinity after $X$.
For bounded conductors, restrict to $|j|>J'$ in the Mellin sum.
The squared coefficient sum tends to zero as $X$ and then $J'$
tend to infinity by Lemma \ref{ellone}. On this fixed set of
conductors $A_Z$ is bounded by a constant times that sum by the
summable ordinate kernel. Thus Lemma \ref{mark} controls the tail.
For fixed indices compatibility eventually holds, and omitted
coefficients are $\le e^{-J_0}$. The limiting coefficients in
Lemma \ref{ellone} are those of $\gamma_h v w_0(v)$ in the variable
$\log v\in[-2,2]$. Their absolutely convergent series multiplied
by $V_2(v)$ recovers $\gamma_hw_0(v)$, with uniform tail controlled
by Lemma \ref{mark} for the constant term. Consequently
\[
 \E_j |(F_j*(B_h-\gamma_hw_0(\cdot/X)T))(y)|=o_W(X).
\]
Also any subsum of $B_h$ has squared norm bounded by
$O(XL\sum |c^{(h)}_{\chi j}|^2+X^{.81})$, since in $A'_Z$ the
ordinate kernel has bounded row sum. The bounds are uniform in
$D,T_0$. Combining the two comparisons with \eqref{retained}
and Proposition \ref{reflect}, and discarding the indices with
total error $>c_2X/1000$ in either ordering, proves \eqref{positive}.

\section{Selecting an exceptional measure}\label{sec:bad}
Fix $c=\min(c_1/(8W),c_2/3000)$ before choosing $s,\eps$.
Suppose that $E_s(\mu)<X^{-\theta-\eps}$ for arbitrarily large $X$.
Restrict first to a residue class modulo $W$ of mass at least $1/W$.
Within this class, take the intersection $A_0$ of one class modulo
$D$ and a closed interval of length $X/T_0$, maximizing
\[
             m_*(DT_0)^{\lambda_0},\qquad
 m_*=\mu(A_0),\qquad DT_0\le X,\quad \lambda_0=\eps/(16s).
\]
Here $D$ is integral and $T_0\ge1$ is real. A maximum exists by
finite support and closed intervals. Write $\mu_*=\mu\ind_{A_0}/m_*$.
Positivity of convolution, and Cauchy on the support of its $s$th
power, give
\[
 (1+sX/(DT_0))^{-1}\le E_s(\mu_*)\le m_*^{-2s} E_s(\mu)
 \le W^{2s}X^{-\theta-7\eps/8},
\]
since $m_*\ge W^{-1}X^{-\lambda_0}$. Thus $DT_0\le X^{1-\theta-3\eps/4}$.
We can now fix the model \eqref{model} for this entire set.

For each $N\in A_0$ at least $c_1J/2$ common indices satisfy
\eqref{positive}. If at least $c_1J/4$ of these had
$(F_j*\F)(y)\ge c_2X/1000$ on both sides, then \eqref{error}
would give at least $c_2X/(2000L^3)$ witnesses per side.
Since $J/|\mathcal K(N)|\ge1/(2W)$ for large $X$ and
$N/(\log N)^3\le1.1X/L^3$, this contradicts \eqref{bad}.
Thus more than $c_1J/4$ indices have at least one side with
\begin{equation}\label{failure}
              (F_j*(\F-B_*))(N-h')<-c_2X/1000 .
\end{equation}
Weighted double counting fixes one ordering and one index on a
subset of $\mu_*$-mass at least $c_0=c_1/8$.
Restrict and normalize there and translate by $-h'$ to obtain
a probability $\nu$. Then $E_s(\nu)\le X^{-b_*}$ and
$\|\nu\|_\infty\le X^{-b_*/(2s)}$ by the event that all samples agree.
For any one class modulo $q$ intersected with an interval of
length $X/U$, $U\ge1$, its $\nu$-mass is at most
\begin{equation}\label{spread}
 \|\nu\|_\infty+c_0^{-1}
 \left(\frac{q}{(q,D)}\max(1,U/T_0)\right)^{-\lambda_0}.
\end{equation}
Indeed translate back and use maximality with modulus $[q,D]$
and parameter $\max(U,T_0)$, or the single atom bound if their
product exceeds $X$.

Put $G=\wh\F-\wh B_*$, $E=\{\alpha:|\wh\nu(\alpha)|\ge L^{-10}\}$.
The bounds of Section \ref{sec:positive} give $\int|G|^2\ll XL^2$,
using also $\sum_{n\ll X}T(n)^2\ll XL$ by Lemma \ref{local}
with an empty small-prime product, or directly by Ramanujan
orthogonality and the same boundary estimate.
Since $\|F_j\|_2^2\le XL^4$, averaging \eqref{failure} and using
Fourier inversion gives
\begin{equation}\label{large}
                         \int_E |G|^2\gg XL^{-4}.
\end{equation}
Indeed the integral of $|\wh F_jG\wh\nu|$ off $E$ is $O(XL^{-7})$,
and on $E$ use Cauchy with $|\wh\nu|\le1$.

\section{Comparison on a single frequency band}\label{sec:match}
For $1\le d\le X^{1-a}$ put $\W_d=\{\alpha:\|d\alpha\|\le X^{-a}\}$.
We prove, uniformly in $d$, for some $c'>0$,
\begin{equation}\label{band}
                  \int_{E\cap\W_d}|G|^2\ll X\exp(-c'J_0).
\end{equation}
The constant $c'$ can decrease between occurrences.
Use $\alpha=b/d+\lambda$, $|X\lambda|\le V=X^{1-a}/d$,
$T_*=X^\xi V$, so $dT_*=X^{1-a+\xi}<X^u$.
For a smooth compactly supported $w$ on $(0,\infty)$ let
$M_v^w(z)=\int w(x)e(vx)x^{z-1}\dd x$.
For $0\le\Re z\le2$ its modulus is
$\ll(1+|v|+|\Im z|)^{-1/2}$, with arbitrary powers of decay
when one of the last two terms dominates the other by a sufficiently
large factor. These follow by the second derivative test and
integration by parts. Plancherel followed by integration by parts
in $\log x$ bounds the inner product in $v$ of two transforms by
$O((1+|\Im(z-z')|)^{-2})$.

On units modulo $d$ expand $e(bn/d)=\sum_\chi b_{b,\chi}\chi(n)$.
The columns have squared norm $d/\varphi(d)$ and are orthogonal
over $b\bmod d$, by additive orthogonality. For $b/d=b'/q$ reduced,
and $\chi$ induced by $\chi^*$ of conductor $r$, the coefficient is
zero unless $q=rs'$ and otherwise equals
\begin{equation}\label{gauss}
 B(b'/q,\chi^*)=
 \frac{\chi^*(b')\mu_M(s')\bar\chi^*(s')\tau_r(\bar\chi^*)}{\varphi(q)},
 \quad \tau_r(\psi_1)=\sum_{v\bmod r}\psi_1(v)e(v/r).
\end{equation}
Indeed projection of units to modulus $q$ forces $r\mid q$.
Inclusion-exclusion for factors of $s'$ leaves only its full
divisor since the numerator is a unit, giving the primitive Gauss
sum of modulus $\sqrt r$.

\subsection{Prime frequencies}
For each induced character the smoothed $\Lambda$ sum against
$\chi(n)e(\lambda n)$ equals
\begin{equation}\label{explicit}
 \ind_{r=1}XM_{X\lambda}^{w_0}(1)
 -\!\!\sum_{\substack{\rho\text{ of }\chi^*\\
           \beta>\sigma_*,\ |\gamma|\le T_*}}
       X^\rho M_{X\lambda}^{w_0}(\rho)
 +O(X^{.1} L^2\sqrt V),
\end{equation}
with $\sigma_*\in[.05,.1]$ independent of $\lambda$.
For details, changing to the primitive character costs $O(L^2)$
on prime powers. Invert on $\Re z=2$ against $-L'/L$.
For $H(z)=(z-1)^{\ind_{r=1}}L(z,\chi^*)$, the disks centered at
$2+ij/10$ of radius $1.99$ have $\log|H|\ll\log(2r(2+|j|))$
by partial summation, with a lower bound at the center by the
Euler product. Jensen counts $O(\log(2r(2+|j|)))$ zeros in
radius $1.98$. Dividing out their linear factors, then applying
the maximum principle, Borel--Carath\'eodory and Cauchy's estimate
in radius $1.96$, gives $H'/H$ as the sum of their reciprocal
differences plus the same logarithmic error. This covers the
strip down to $.05$ and also justifies the local counts used above.
Up to height $X^2+2$ choose $\sigma_*$ at distance $\ge X^{-4}$
from all listed real parts, possible by the total count.
On its vertical line the integral of $|L'/L|$ over each unit
segment is $O(L^2)$ by integrating the simple fractions.
Choose horizontal edges at heights of absolute value in
$[X^2,X^2+1]$ avoiding ordinates by $\gg1/L$.
Rapid decay handles these edges and zeros beyond $T_*$, and
integration on the new line gives \eqref{explicit}.

Nonunits cost $O(L^2)$ pointwise. By column orthogonality the
remainder in \eqref{explicit} costs $O(X^{1.2-2a}L^5)$ in squared
integral over the band. For any selection of zeros, the same
argument and the real-line inner product above give the bound
\begin{equation}\label{zeroms}
               O\left(XL^2\sum_{\chi\bmod d}\sum_\rho e^{-2u_\rho}\right),
\end{equation}
using the $O(L)$ zeros per unit height. Those with $\beta\le1/2$
therefore cost $O(X^u L^3)$. For $.001\le v\le1/2$ the classical
Montgomery and Huxley bounds as recorded in
\cite[(1.4)--(1.5)]{cgl} give for fixed $v$ the count
\[
 \sum_{\chi\bmod d} N(1-v,T_*,\chi)
 \ll (dT_*)^{v\min(3/(1+v),3/(2-3v))+o(1)}
 \le (dT_*)^{(12/5)v+o(1)} .
\]
A fixed mesh of width $10^{-6}$, counting at the larger $v$ and
weighting at the smaller, saves a fixed power in \eqref{zeroms},
since $.805\cdot12/5=1.932$. Use the total count at the last endpoint.
For $J_0/L<1-\beta<.001$ apply the first bound of \eqref{pintz}
with $M=K=d$ and $U=T_*$, since quotient conductors divide $d$.
The layer $n\le u_\rho<n+1$ has
$\ll(n+2)\exp(1.53u(n+1))$ zeros, so the cost is
$\ll X\exp(-c'J_0)$. The remaining zeros number $\exp(O(J_0))$.

\subsection{Product frequencies}
For $R_h$ the nonunit contribution has squared integral
$\ll X^{1-\theta+o(1)}$ even on the circle, since each removed
integer has a prime factor $>X^\theta$ dividing $d$.
In the unit expansion the character sum against $e(\lambda n)$ is
\[
          X\sum_{|j|\le T_*} c^{(h,d)}_{\chi j}
                        M_{X\lambda}^{V_2}(1+it_j)+O(X^{-10}),
\]
where the coefficient uses the induced character.
This is the Fourier series of $V_1(e^x)e(X\lambda e^x)$ on $[-2,2]$
evaluated at $x=\log(n/X)$, with basis $e^{-it_jx}$.
The factor $1/v$ in $V_2$ accounts for $\dd x=\dd v/v$.
The omitted tail decays to arbitrary order. Column orthogonality
and the summable inner product kernel bound the squared integral
for any coefficient errors by $O(XL)$ times their squared sum.

Replacing induced values by primitive ones costs a fixed power.
For precision, split into the prime boxes of Lemma \ref{tiny},
separate the smooth factor, and telescope the $h$ factors.
The changed normalized polynomial is $O(LX^{-x_i})$ because
only primes dividing $d$ are removed. For each $r\mid d$ apply
\eqref{mv} to the remaining product of length $\asymp X^{1-x_i}$
and bounded multiplicities. Its contribution after the change
is at most
$X^{-2x_i+(u-1+x_i)_++o(1)}\ll X^{-.38}$
to the squared coefficient sum, including the divisor and logarithmic
losses. By Lemma \ref{tiny}, primitive coefficients below $e^{-J_0}$
in modulus cost $\ll XL^C\tau(d)e^{-10^{-5}J_0}$ in squared integral.
There are at most $\exp(O(J_0))$ remaining indices.

\subsection{Removing incompatible sources}
Consider any one remaining character and ordinate, writing
$\rho=\beta+i\gamma$ also for $1+it_j$ in a product term.
The amplitude has the shape $B(b'/q,\chi^*)X^\rho
M_{X\lambda}^w(\rho)$ times a bounded scalar. For $q=rs'\le X$
the sum of its squared integrals over reduced numerators,
restricted by $b'/q+\lambda\in E$, is at most
\begin{equation}\label{incompat}
 \frac{C XL^{22}}{s'}\left(\|\nu\|_\infty+
      \left(\frac q{(q,D)}\max(1,(1+|\gamma|)/T_0)\right)^{-\lambda_0}\right).
\end{equation}
Indeed use $\ind_E\le L^{20}|\wh\nu|^2$, replace the squared
coefficient by $r/\varphi(q)^2$ and include all numerators.
Orthogonality leaves pairs with $q\mid y-y'$. The Fourier transform
of $|M_v^w(\rho)|^2$ at $z'$ is $O((1+(1+|\gamma|)|z'|)^{-2})$:
by Plancherel it is a translated correlation, with phase
$\gamma\log(x/(x+z'))$ whose derivative on the common compact
support has modulus $\gg|\gamma z'|$. Apply \eqref{spread} in
dyadic shells about $y$ with initial width $X/(1+|\gamma|)$,
using $z'=(y-y')/X$ and $qr/\varphi(q)^2\ll L^2/s'$.
This proves \eqref{incompat}. For an incompatible source, either
$r/(r,D)>X^\kappa$ or its height is too large. Summing $1/s'$
thus gives a fixed power saving, even after taking the triangle
inequality over $\exp(O(J_0))=X^{o(1)}$ sources.

\subsection{Matching compatible sources}
For each primitive character of conductor $r$, the finite expansion is
\begin{align}
 T(n)\bar\chi(n)&=\sum_{\substack{s'\le R\\(s',r)=1}}
 \sum_{b'\bmod rs'}^* A_{s'} B(b'/(rs'),\chi)e(-b'n/(rs')),\notag\\
 A_{s'}&=\frac{\varphi(r)}r\sum_{v\mid\rad(r)}
                    \frac{\omega_0(\log(vs')/\log R)}{\varphi(v)}.
 \label{expT}
\end{align}
Split the squarefree denominator into its part $v$ supported on $r$
and the rest. On units $c_v(n)=\mu_M(v)$, and the primitive Gauss
expansion gives \eqref{expT}. Thus $0\le A_{s'}\le1$,
and for $s'\le\sqrt R$,
$|1-A_{s'}|\le X^{-.0004+o(1)}$ since missing divisors exceed $R^{.4}$.
Take $A_{s'}=0$ above $R$.

For one source, including the pole, Poisson summation after multiplication
by the smooth power puts a copy of the corresponding Mellin kernel
at each center $b'/q$, $q=rs'$. Retain radius
$H'=X^\xi(1+|\gamma|)/X$, with total error $O(X^{-10})$
by integration by parts. The copies for this source are disjoint,
since their spacing is at least $1/(rR^2)$ and
$rR^2X^\xi(1+|\gamma|)=o(X)$. If $|\gamma|>T_*$ (or $|j|>T_*$),
the corresponding kernel about a matching center on the band is
negligible by nonstationarity, so it may be included.
For centers matching $b/d$, the error from $A_{s'}-1$ has squared
integral bounded by
\[
 \ll X\sum_{rs'\mid d}|1-A_{s'}|^2 r/\varphi(rs')
                   \ll X^{1-.0005+o(1)}
\]
by Plancherel, separating $s'\le\sqrt R$ and using $\tau(d)=X^{o(1)}$.

For fixed $q$, the total length of overlaps with nonmatching
$d$-arcs is $O(qH' X^{-a})$. If $dH'>1/4$, count $O(1+dH')$
arcs per center. Otherwise exclude the zero residue and count
$0<\|db'/q\|\le X^{-a}+dH'$ on the grid of spacing $(q,d)/q$
with multiplicity $(q,d)$. This gives at most $2q(X^{-a}+dH')$
choices, each of length at most $2\min(H',X^{-a}/d)$.
The squared kernel is $\ll X^2/(1+|\gamma|)$, so by \eqref{gauss}
the cost summed over $s'$ is $O(X^{1+\xi-a}L^3)$.
The triangle inequality over $X^{o(1)}$ sources, and \eqref{error},
complete \eqref{band}.

\subsection{Discarding the model}
From $E$ remove $\W_{rs'}$ for $1\le s'\le S$ for each pole or
compatible zero with $u_\rho\le J_1$ and each selected product
coefficient of modulus $\ge e^{-J_1}$. Call the remainder $E'$.
There are $\exp(O(J_1))$ sources by \eqref{pintz} and
Lemma \ref{ellone}. All these steps are $\le X^{1-a}$ and their
bands cover the respective small-$s'$ copies, by \eqref{compat}
and $rs'H'\le X^{-\theta-.73\eps+\xi+o(1)}$.
By \eqref{band} the removed squared $G$ mass is negligible since
$J_1=o(\log S)$ and $\log S=o(J_0)$.
For one retained source the larger $s'$ copies on $E$ cost
\[
 \ll XL^{23}\left(\sum_y\nu(y)^2+
          S^{-1}\max_{1\le n\le 2X}\tau(n)\right)
\]
in squared integral. Use the numerator argument of \eqref{incompat}
before applying the spread estimate: diagonal pairs pay the harmonic
sum, while off-diagonal pairs require $s'\mid y-y'$.
This saves $\exp(-(\log S)/2)$ per source. The other sources cost
$\ll X\exp(-c'J_1)$ in total by the ordinary norm bounds in
Section \ref{sec:positive}, since the small product coefficients
have squared sum $\ll e^{-J_1}$. Thus \eqref{large} and \eqref{band}
give
\begin{equation}\label{remaining}
 \int_{E'}|\wh\F|^2\gg XL^{-4},\qquad
 \sup_{d\le X^{1-a}}\int_{E'\cap\W_d}|\wh\F|^2
                           \ll X\exp(-c'J_1).
\end{equation}

\section{When many steps have large overlap}\label{sec:overlap}
We need a finite combinatorial observation. Put
$\zeta_0=t_0^{-1/2}$ and $Z=X^{\zeta_0}$. For any probability
$\omega$ on the integers in $[-X^2,X^2]$ write
$\rho(v)=\sum_y\omega(y)\omega(y+v)$ and $m=1/\rho(0)$.
Then $\rho\ge0$, $\sum\rho=1$ and $\rho\le1/m$.
\begin{lem}\label{many}
Suppose $X^{.195}\le m\le X$, $m^{.47}\le B\le m$, and
$R_0=m/B\ge X^\delta$ for a fixed $\delta>0$. Fix $C>0$ and set
\[
 \mathcal S=\{1\le d\le CX/B:\ \sum_{1\le n\le B}\rho(nd)
                                           \ge B/(mZ)\}.
\]
There is a set $\D$ of at most $Z^{80}$ positive integers
$\le X Z^{80}/m$ such that
\[
 \#\{d\in\mathcal S:\|d\alpha\|\le Z/B\}\ge R_0/Z
 \quad\Longrightarrow\quad \min_{D\in\D}\|D\alpha\|\le Z^{80}/m .
\]
If there are no such frequencies one may take $\D=\{1\}$.
\end{lem}
\begin{proof}
Denote the steps counted at a given frequency by $S_1$ and their
number by $M$. Then $R_0/Z\le M\le|\mathcal S|\le R_0Z^2$ by
summing $\rho(v)\tau(v)$ over positive $v$, since
$\tau(v)\le Z^{o(1)}$ here. Let $\pi$ be the law of $nd$ for
uniform independent $n\le B$, $d\in S_1$.
Then $\int|\wh\omega|^2\Re\wh\pi\ge1/(mZ)$.
Jensen for the probability density $m|\wh\omega|^2$ gives
$\int|\wh\pi|^4\ge1/(mZ^4)$.
For four independent uniform $d_i\in S_1$ let $N(\mathbf d)$ count
solutions to $n_1d_1+n_2d_2=n_3d_3+n_4d_4$ in $[1,B]^4$.
Orthogonality yields $\E N(\mathbf d)\ge B^3/(R_0Z^5)$.

Put $g=\gcd(d_1,\ldots,d_4)$ and $Q=\max_i d_i/g$.
If the solution vectors span dimension three, then $N(\mathbf d)
\ll B^3/Q$. Indeed projecting away a maximal coordinate gives a
congruence lattice of index $Q$ in $\Z^3$ by primitivity.
Three independent projected solutions span a sublattice of determinant
$V$. In each of its $V/Q$ cosets the translates of its fundamental
parallelepiped at solution points are disjoint up to boundaries
and lie in a box of side $O(B)$, giving the bound.
Otherwise let $\lambda$ be the sup norm of a shortest nonzero
integral relation, allowing arbitrary signs. Packing in a plane
gives $N(\mathbf d)\ll1+B^2/\lambda^2$. By fixing all but one
$d_i$ in a given relation, $\Pr(\lambda\le t)\le(2\lfloor t\rfloor+1)^4/M$.
Dyadic summation about $M^{1/4}$ gives
$\E\lambda^{-2}\ll M^{-1/2}$. The cost $O(1+B^2/\sqrt M)$ is
$o(B^3/(R_0 Z^5))$ since $R_0/(B\sqrt M)\le Z^{1/2}m^{-.205}$.
Thus $\E(1/Q)\ge1/(R_0Z^6)$.

Given $d_1$, the divisor $g$ has $Z^{o(1)}$ choices, so
$\Pr(Q\le V)\le Z^{o(1)}(V/M)^3$. By dyadic summation the part of
$\E(1/Q)$ below $R_0/Z^{10}$ is $\le Z^{-17+o(1)}/R_0$, and
above $R_0Z^{10}$ it is $\le Z^{-10}/R_0$. Hence the intermediate
range has probability at least $Z^{-17}$. Fix $d_1$ and then one
divisor $g$ retaining conditional probability at least $Z^{-18}$.
Projecting onto $d_2$ gives at least $R_0Z^{-19}$ values
$t\le R_0Z^{10}$ with $gt\in S_1$.
List in advance all $g$ with at least $R_0Z^{-20}$ such multiples
in $\mathcal S$. There are at most $Z^{23}$ by the divisor bound
and each is $\le CXZ^{20}/m$.

Finally put $T'=R_0Z^{10}$, $\Delta=Z/B$. Take a reduced
approximation $a/b$ to $g\alpha$ with $b\le\lceil4T'\rceil$ and
error $\le1/(4bT')$. At most
$(T'/b+1)(2b\Delta+2)\ll T'(\Delta+1/b)$ values $t\le T'$
can have $\|tg\alpha\|\le\Delta$, by counting residues.
Thus $b\le Z^{31}$ and $b\Delta=o(1)$, forcing all such $t$ to be
multiples of $b$. The largest is at least $bR_0Z^{-19}$, so
$\|bg\alpha\|\le Z^{20}/m$. Take all products of listed $g$ and
integers $b\le Z^{31}$.
\end{proof}

\section{Iterated extraction of a frequency band}\label{sec:last}
We derive a contradiction from \eqref{remaining}. The estimates
below concern the same function $\F$ throughout the iteration.
Only the probability and the integration set change.

\subsection{A free summation variable}
Let $\omega,\rho,m$ be as above and $E_1$ a set where
$|\wh\omega|\ge\delta_1$ avoiding $\|q\alpha\|\le X^{-1/2}$
for $q\le S$. Put $U_K=\sum_{k\le K}\min(X/k,\|k\alpha\|^{-1})$.
We claim
\begin{equation}\label{free}
 \int_{E_1} U_K^2\ll\delta_1^{-2}\exp(O(L/l))
                ((K^2+X)/m+X/S),\qquad 1\le K\le X .
\end{equation}
Take $Q=\lceil\sqrt X\rceil$, $\alpha=a/q+\beta$ reduced with
$q\le Q$, $|\beta|\le1/(qQ)$, so $q>S$.
For any reduced approximation with error $\le1/q^2$ one has
$U_K\ll L^2(X/q+K+q)$. Indeed in blocks of length $\lfloor q/2\rfloor$
the points are $1/(2q)$ separated, the first block stays that far
from zero, and in later blocks use $X/k$ on the closest point.
For $q=1$ use the harmonic sum. In fact
\[
         U_K\ll L^2\left(K+Q+\frac{X}{q(1+X|\beta|)}\right).
\]
For $|\beta|\le1/X$ this follows at once. Otherwise approximate
again to order $Q'=\lceil2/(q|\beta|)\rceil$. The new fraction
is distinct and its denominator satisfies $1\le qq'|\beta|+q/Q'$,
so $q'\asymp1/(q|\beta|)$ and $X/q'\ll Q$. This proves the claim
on $U_K$. For the first two terms use $|E_1|\le1/(m\delta_1^2)$.
For fixed $\beta$, sum over all numerators to bound
$\sum_{a\bmod q}\ind_{E_1}(a/q+\beta)\le
\delta_1^{-2}q\sum_{q\mid v}\rho(v)$ by orthogonality.
Integration in $\beta$ thus costs, up to logarithms, $X\delta_1^{-2}\sum_{S<q\le Q}q^{-1}\sum_{q\mid v}\rho(v)$.
The diagonal pays $O(L/m)$ and the other terms use $\tau(|v|)/S$,
as required.

\subsection{A decomposition with a variable stopping point}
Let $D_0=\min(m^{.48},X^{a'})$ with $m\ge X^{b_*}$.
For the squarefree products $\mathcal P$ of primes $\le X^\theta$
(including one), and $1<D'\le D_0$,
\begin{equation}\label{prefix}
 H(n)=\sum_{\substack{d\mid n,\ d\in\mathcal P\\d<D'}}\mu_M(d)
 +\sum_{\substack{d\mid n,\ d\in\mathcal P\\
           d/P^-(d)<D'\le d}}\mu_M(d)
              \ind_{P^-(n/d)\ge P^-(d)} .
\end{equation}
Here $P^-(1)=\infty$ and $d=1$ is excluded from the second sum.
In inclusion-exclusion order selected primes decreasingly and
stop at the first crossing. Summing over all smaller primes
remaining gives the weak inequality, including repeated factors.
This also holds when $D'>X^\theta$.

Apply \eqref{prefix} to $H$ and to the first variable in $H\star H$
at $D_0$. If the latter does not stop, expand the second at
$D_0/d_1$ where $d_1$ is the first selected product. In the
unstopped terms there are one or two free variables and selected
product $<D_0$. Separate into dyadic boxes, summing over the longer
free variable by partial summation. The other variables have
product $\ll X^{(1+a')/2}$ and multiplicity bounded by a fixed
divisor function. Thus these terms are bounded by
$\exp(O(L/l))U_K$ for $K\ll X^{(1+a')/2}$.

If the last prime is below $D_0$, take the combined selected
product in $[D_0,D_0^2)$ as one variable. Otherwise the last
prime alone forms its entire prefix on that side, and we take it
as one variable. In the latter case any earlier nonstopping
first divisor stays on the other side. The only comparison across
the two groups is the least prime condition in \eqref{prefix}.
Separate it exactly by expanding a half-interval indicator
on an integer period greater than $4X+10$, replacing infinity
by $\lfloor X\rfloor+1$. The normalized Fourier coefficients have
absolute sum $O(L)$ by the geometric sum. Separate the smooth log
weight by Fourier inversion in $\log(n/X)$ at cost $O(L)$.
Group variables by their products, with multiplicity bounded by
a fixed divisor function, and use dyadic intervals.
The stopped contribution is thus a superposition of
\begin{equation}\label{bilinear}
 \sum_{k\asymp M}\sum_{n\asymp B}a_k b_n e(kn\alpha),\quad
 MB\asymp X,\quad D_0/2\le B\le\max(D_0^2,X^\theta),
\end{equation}
with bounded coefficients after extracting total variation
$\exp(O(L/l))$. We take $k\in[M,2M)$, $n\in[B,2B)$, with
$O(L^2)$ possible pairs of scales. In particular
$B/m\le\max(m^{-.04},X^{-\eps/4})$.

\subsection{The iteration}
Set $\lambda_i=10^i l^{-.85}$, $i_{\max}=\lceil3/\zeta_0\rceil$.
Then $\lambda_i\le l^{-.8}$ for large $X$ and $i\le i_{\max}$.
Start with $\omega_0'=\nu^{*s}$ and $E_0'=E'$.
The pole deletion guarantees the avoidance condition in \eqref{free}.
At stage $i$ we have a probability $\omega_i'$ supported in
$[-X^2,X^2]$ and $E_i'\subseteq E'$ with
\begin{align}
 m_i=\|\omega_i'\|_2^{-2}&\ge X^{b_*+i\zeta_0/2},\quad
 |\wh{\omega_i'}|\ge\delta_i=2^{-i}L^{-10s}\quad\text{on }E_i',
 \notag\\
 \int_{E_i'}|\wh\F|^2&\ge X\exp(-\lambda_iL/2).\label{induct}
\end{align}
The base case follows from \eqref{remaining}.
Write $m=m_i$, $\omega=\omega_i'$, $\lambda=\lambda_i$.
The free contribution has squared integral at most
$X\exp(O(L/l))(X^{a'-b_*}+1/S)\ll X\exp(-(\log S)/2)$
by \eqref{free}. For each remaining scale put $U=\lceil128M\rceil$,
$I_B=[B,2B)\cap\Z$, and
\[
 K_U(x)=U^{-1}\Big|\sum_{0\le j<U}e(jx)\Big|^2,\qquad
 \mathcal R(\alpha)=\int_{\T}|\wh\omega(\beta)|^2
       \sum_{n,n'\in I_B}K_U(n\alpha-n'\beta)\dd\beta.
\]
On any measurable $F\subseteq E_i'$ the squared integral of
\eqref{bilinear} is $\ll M\delta_i^{-2}\sup_F\mathcal R$.
Indeed test against a unit $L^2(F)$ function $z$, use Cauchy
in $k$, and majorize the second sum of squares by extending
$k$ to all integers with weights $2(1-|k|/U)_+$.
Expansion gives the nonnegative Fej\'er kernel. Bound the product
of the two test values by the mean of their squares, use symmetry
and $\ind_F(\beta)\le\delta_i^{-2}|\wh\omega(\beta)|^2$.
This proves the row bound by duality.

Outside the union of sets $\mathcal R\ge B e^{-\lambda L}$
the stopped terms cost $\ll X\exp(-\lambda L+O(L/l))$ in squared
integral by Minkowski. Thus for some pair of scales the corresponding
set $H_i\subseteq E_i'$ has
$\int_{H_i}|\wh\F|^2\ge X e^{-.7\lambda L}$.
With $\rho$ as in Section \ref{sec:overlap}, put
$c_d=\sum_{n'\in I_B}\rho(d n')$ for $1\le d<U$.
Expansion of $K_U$ gives the constant term $|I_B|^2/m$ and
the other terms
$2\Re\sum_{1\le d<U}(1-d/U)c_d\sum_{n\in I_B}e(dn\alpha)$.
Hence
\begin{equation}\label{rows}
 \sum_{d<U}c_d\le e^{O(L/l)},\quad c_d\le 2B/m,\qquad
 \sum_{\substack{1\le d<U\\\|d\alpha\|\le e^{2\lambda L}/B}}c_d
                    \ge e^{-1.1\lambda L}\quad(\alpha\in H_i).
\end{equation}
The first estimate uses the divisor bound on positive differences.
The constant term is negligible by the saving in $B/m$.
For the far terms use the geometric sum bound $O(Be^{-2\lambda L})$.

If $B\ge X^{a+\eps/64}$ then $U<X^{1-a}$ and
$e^{2\lambda L}/B<X^{-a}$. Integrating \eqref{rows} against
$|\wh\F|^2$ gives some band of mass $\ge X e^{-3\lambda L}$,
contradicting \eqref{remaining} since $\lambda L=o(J_1)$.
Otherwise $D_0=m^{.48}$, so $B\ge m^{.47}$, $m<X$ and
$m/B\ge X^{b_*-a-\eps/64}$. Apply Lemma \ref{many} with $C$
large enough to include $d<U$.

Where at least half the last lower bound of \eqref{rows} comes
from $d\in\mathcal S$, at least $m/(BZ)$ such steps satisfy
$\|d\alpha\|\le Z/B$, since $\lambda=o(\zeta_0)$.
These points are covered by $Z^{80}$ bands from Lemma \ref{many},
all allowed in \eqref{remaining} since $b_*>a$. If they account
for half the mass on $H_i$, one such band has mass
$\ge X\exp(-.7\lambda L-80\zeta_0L)/2$, again impossible since
$\zeta_0L=o(J_1)$. Otherwise integrate on the remaining points
to find $d\notin\mathcal S$, $1\le d<U$, for which
\[
 E_{i+1}'=H_i\cap\{\alpha:\|d\alpha\|\le e^{2\lambda L}/B\},
 \qquad \int_{E_{i+1}'}|\wh\F|^2\ge X e^{-3\lambda L}.
\]
Take $K=\lfloor B e^{-3\lambda L}\rfloor$ and convolve $\omega$
with the uniform probability on $0,d,\ldots,(K-1)d$ to form
$\omega_{i+1}'$. Its new Fourier multiplier differs from one by
at most $2\pi e^{-\lambda L}$ on $E_{i+1}'$. The support increases
by $O(X)$ per step, hence remains in the stated interval. Moreover
\[
 \|\omega_{i+1}'\|_2^2=
 \frac1K\left(\frac1m+2\sum_{n<K,\ n\ge1}(1-n/K)\rho(nd)\right)
 \le\frac{1+2B/Z}{Km}\le\frac1{m Z^{1/2}}
\]
because $B\ge X^{.09}$ and $3\lambda=o(\zeta_0)$.
This propagates \eqref{induct} since $\lambda_{i+1}=10\lambda_i$.
At $i_{\max}$ we have $m_i>X$, whereas the small-$B$ alternative
requires $m_i<X$. This final contradiction proves Theorem \ref{main}.
\hfill$\square$

\subsection*{Scope of the argument}
The starting inequality for the row estimate requires a power
saving in $B/m$. A measure on a single integer has $m=1$ even
after taking any convolution power of that measure. Thus this
argument gives no uniform lower bound at an individually
prescribed even integer. Also, decreasing $\theta$ changes the
simplex integrals and the support of the correction terms.
The positive margin in \eqref{retained} is specific to the chosen
parameters.

\section*{Acknowledgments and computation}
The question and the distinction between common shifts and common
witnesses come from the public discussion \cite{project}.
OpenAI Codex assisted substantially with the development of the
argument, the mathematical exposition and the checking code.
The supplementary Python script reproduces the integer enclosures
and checks selected finite identities. The analytic estimates are
given as mathematical arguments and have not been formally verified.

\end{document}